\documentclass[11pt,reqno,letterpaper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,mathtools,amssymb,booktabs,array}
\usepackage[letterpaper,textwidth=6.35in,textheight=9.05in,centering]{geometry}
\usepackage{xcolor,tikz,ytableau}
\definecolor{ink}{HTML}{204965}
\definecolor{sea}{HTML}{14726D}
\definecolor{clay}{HTML}{A64C26}
\usepackage[hypertexnames=false,colorlinks=true,linkcolor=ink,citecolor=sea,
 urlcolor=ink,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Spectral Lefschetz decompositions of Grassmannians},
 pdfauthor={Richard Eager},pdfsubject={The quantum spectrum and residual categories}}
\allowdisplaybreaks[1]
\newtheorem{introthm}{Theorem}

\newtheorem{introcor}[introthm]{Corollary}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\bk}{\Bbbk}
\newcommand{\cA}{\mathcal A}
\newcommand{\cB}{\mathcal B}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cE}{\mathcal E}
\newcommand{\cI}{\mathcal I}
\newcommand{\cO}{\mathcal O}
\newcommand{\cP}{\mathcal P}
\newcommand{\cQ}{\mathcal Q}
\newcommand{\cR}{\mathcal R}
\newcommand{\cU}{\mathcal U}
\newcommand{\cZ}{\mathcal Z}
\newcommand{\Gr}{\operatorname{Gr}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\SU}{\operatorname{SU}}
\newcommand{\Perf}{\operatorname{Perf}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\RHom}{\operatorname{RHom}}
\newcommand{\Hom}{\operatorname{Hom}}

\newcommand{\Span}{\operatorname{span}}
\newcommand{\QS}{\operatorname{QS}}

\newcommand{\Sch}{\mathbb S}
\newcommand{\LL}{\mathbb L}
\newcommand{\RR}{\mathbb R}
\newcommand{\ang}[1]{\langle #1\rangle}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\mathrm d}
\newcommand{\re}{\operatorname{Re}}
\newcommand{\im}{\operatorname{Im}}
\newcommand{\opp}[1]{{}^{\perp}#1}
\newcommand{\floor}[1]{\lfloor #1\rfloor}
\newcommand{\zetaN}{e^{2\pi\ii/N}}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sectionref}[1]{\S\ref{#1}}
\begin{document}
\title[Spectral Lefschetz Decompositions of Grassmannians]
{Spectral Lefschetz Decompositions of Grassmannians}
\author{Richard Eager}
\date{}

\begin{abstract}
We prove the quantum spectrum conjecture of Kuznetsov and Smirnov
for ordinary Grassmannians in characteristic zero. We construct
a Lefschetz decomposition of the bounded derived category of
coherent sheaves on each such Grassmannian.
The quantum spectrum carries a cyclic action that rotates the
values of the first Chern class. Each orbit with nonzero values
contributes one exceptional generator to the block repeated under
Pl\"ucker twist. The points over zero individually index completely
orthogonal exceptional generators of the residual category.

We compute the residual polarization and classify all rectangular
enlargements of the repeated block, proving Kuznetsov's conjecture
on residual length. The orbit lengths give sharp lower bounds for
all partial sums of the block ranks in any admissible Lefschetz
decomposition.
We construct the generators by mutating Kapranov's bundles as a
line rotates about the origin in the plane of first Chern class
values. Within the span of the bundles on the positive side, a
categorical grade restriction rule detects the repeated block by
vanishing of derived maps to finitely many Schur bundles.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

Dubrovin's conjecture \cite[\S4.2.2]{Dub} links generic semisimplicity
of big quantum cohomology to the existence of a full exceptional
collection. For complex flag varieties \(G/P\), Li, Liu, Yu and Zhang
\cite[Theorem~1.2 and Corollary~1.3]{LLYZ} deduce this part of the
conjecture from their semisimplicity theorem and the construction
of full exceptional collections by Samokhin and van der Kallen
\cite[Theorem~14.5]{SvK}.
For Grassmannians, Galkin,
Golyshev and Iritani \cite{GGI} proved Gamma conjecture~II by relating
mutations of Kapranov's collection \cite{Kap} to the asymptotics of
the quantum connection. Kuznetsov and Smirnov proposed that the
spectrum of \emph{small} quantum cohomology predicts the width of a
Lefschetz rectangle and the structure of its residual category.

Let \(Y\) be a Fano variety of index \(i_Y\) over an algebraically
closed field of characteristic zero, with generically semisimple big
quantum cohomology. Write \(\QS_Y\) for the spectrum of the small
quantum cohomology algebra at Novikov parameter one, and
\(\QS_Y^\times\) and \(\QS_Y^\circ\) for its parts where \(c_1(Y)\)
acts by a nonzero and by the zero eigenvalue. The grading induces an
action of \(\mu_{i_Y}\) on \(\QS_Y\). The conjecture of Kuznetsov
and Smirnov \cite[Conjecture~1.3]{KS}, also formulated in Kuznetsov's
ICM survey \cite[Conjecture~3.5]{Kuz}, has three parts.
\begin{enumerate}
\item There is an \(\Aut(Y)\)-invariant exceptional collection with
\(\operatorname{length}(\QS_Y^\times)/i_Y\) terms that extends to a
rectangular Lefschetz collection of \(i_Y\) twists.
\item Its residual category is a completely orthogonal
\(\Aut(Y)\)-invariant sum of components indexed by the points
\(\xi\in\QS_Y^\circ\). The component at \(\xi\) is generated by an
exceptional collection whose length is that of the localization of
\(\QS_Y^\circ\) at \(\xi\).
\item The induced polarization maps the component at \(\xi\) to the
component at \(g\xi\), for a generator \(g\) of \(\mu_{i_Y}\).
\end{enumerate}

We prove this conjecture for ordinary Grassmannians
(Corollary~\ref{cor:KS}). For \(\Gr(k,N)\) a convergence problem in
two-dimensional \(\SU(k)\) gauge theory with \(N\) fundamentals
suggests the choice of generators
(Appendix~\ref{sec:physics}). Over \(\C\) we identify the repeated
block inside a single exceptional collection realizing Gamma
conjecture~II (Corollary~\ref{cor:stokesblocks}). By specializing
equivariant projections we assign spectral points to every admissible
subcategory (Lemma~\ref{lem:labels}) and obtain sharp lower bounds
on the partial sums of the block ranks (Theorem~\ref{thm:ranks}).

\begin{definition}[Spectral labels]\label{def:labels}
For \(X=\Gr(k,N)\), \(1\le k<N\), put \(\cI=\{I\subset\Z/N\Z:|I|=k\}\) and
\begin{equation}\label{eq:sums}
 \zeta=\zetaN,\qquad S_I=\sum_{j\in I}\zeta^j,\qquad
 \cZ=\{I\in\cI:S_I=0\},\qquad
 w=\frac{\binom Nk-|\cZ|}{N}.
\end{equation}
A grading orbit under \(I\mapsto I+1\) is \emph{free} if it has
length \(N\) and \emph{short} otherwise.
\end{definition}
At Novikov parameter one the spectrum of \(X\) has one reduced point
per \(I\), with \(c_1(X)\)-value \(N e^{-\pi\ii(k-1)/N}S_I\)
(\sectionref{sec:quantum}). Since \(S_{I+1}=\zeta S_I\), all orbits
off \(\cZ\) are free and \(w\) counts them.

Work over an algebraically closed field \(\bk\) of characteristic zero.
Write \(\cD=D^b(\operatorname{coh}X)\), \(\ell=N-k\), \(d=k\ell\),
\((1)\) for Pl\"ucker twist, \(\LL,\RR\) for left and right mutation
and angle brackets for thick span (\sectionref{sec:conventions}).

\begin{definition}[Lefschetz decompositions and rectangles]\label{def:lefschetz}
A subcategory of \(\cD\) is \emph{admissible} if its inclusion has
both adjoints. A \emph{Lefschetz decomposition} is a semiorthogonal
decomposition
\(\cD=\ang{\cA_0,\cA_1(1),\ldots,\cA_{N-1}(N-1)}\) into admissible
blocks with \(\cA_0\supseteq\cdots\supseteq\cA_{N-1}\), some of which
may be zero. An admissible \(\cA\subseteq\cD\) is a
\emph{rectangular block} if \(\cA,\cA(1),\ldots,\cA(N-1)\) are
semiorthogonal in this order. Its \emph{width} is
\(\operatorname{rank} K_0(\cA)\), and it is \emph{full} if these
\(N\) twists generate \(\cD\). Its \emph{residual category} is their
common right orthogonal, consisting of the \(F\) with
\(\RHom_X(\cA(j),F)=0\) for \(0\le j<N\).
\end{definition}
The number \(N\) of twists is forced. Since
\(\omega_X\simeq\cO_X(-N)\), Serre duality gives
\(\operatorname{Ext}^d_X(F(N),F)\simeq\operatorname{End}_X(F)^\vee\),
so at most \(N\) consecutive twists of a nonzero object can be
semiorthogonal.

\begin{introthm}[Spectral Lefschetz theorem]\label{thm:main}
The orbits \(O\) outside \(\cZ\) index an \(\Aut(X)\)-invariant
exceptional collection \((B_O)\) of length \(w\). The points
\(I\in\cZ\) index completely orthogonal exceptional objects \(Z_I\).
Together they give, with \(\cB=\ang{B_O}\),
\begin{equation}\label{eq:main}
 \cD=\ang{\cR,\cB,\cB(1),\ldots,\cB(N-1)},\qquad
 \cR=\bigoplus_{I\in\cZ}\ang{Z_I}.
\end{equation}
The action of \(\Aut(X)\) on the summands of \(\cR\) agrees
with its action on \(\cZ\). For the induced
polarization \(\tau=\LL_{\cB}\circ(1)\) on \(\cR\),
\[
 \tau\ang{Z_I}=\ang{Z_{I+1}},\qquad
 \tau^p Z_I\simeq Z_I[pd/N]
 \quad\text{if the orbit of \(I\) has length \(p\)}.
\]
Such generators are given explicitly by \eqref{eq:introgen} below,
for every generic direction \(a\) in the sense of
Definition~\ref{def:height}.
\end{introthm}

\begin{introcor}\label{cor:KS}
Ordinary Grassmannians satisfy the quantum spectrum conjecture of
Kuznetsov and Smirnov \cite[Conjecture~1.3]{KS}, \cite[Conjecture~3.5]{Kuz}.
\end{introcor}

Here the index is \(N\), and each localization of \(\QS_X^\circ\)
has length one by \sectionref{sec:quantum}. The shift in
Theorem~\ref{thm:main} is integral since a label of period \(p\) is
a union of cosets of the subgroup of order \(N/p\), so \(N/p\)
divides \(k\). Invariance is setwise up to isomorphism. Projective
linear transformations fix the labels. For \(N=2k\ge4\) the extra
involution sends \(I\) to \(I^c+k\).

In \eqref{eq:main} the first block is \(\ang{\cR,\cB}\), and only
\(\cB\) repeats. On \(\Gr(2,4)\) the four sides of the square form
one orbit and contribute one generator to \(\cB\). The diagonals give
two points over zero. In \sectionref{sec:planes} we identify their
objects with the two spinor bundles, exchanged up to shift by \(\tau\).
An empty zero fiber predicts a full rectangle. This occurs for
adjoint varieties of non-simply laced type
\cite[Theorem~1.6 and Conjecture~1.7]{KS}. Smirnov settled the
last case, of type \(F_4\), in \cite[Corollary~1.2]{Sm}.

\subsection{The rotating line}\label{sec:generators}
The generators come from Kapranov's collection by mutations
dictated by a line rotating about the origin of the plane of
\(c_1\)-values. We first recall how a Lefschetz decomposition is
encoded by a single exceptional collection.

\begin{definition}[Lefschetz basis, Fonarev {\cite[Definition~2.2]{Fon}}]\label{def:basis}
A \emph{Lefschetz basis} is an exceptional collection in
\(\cA_0\) whose subcollections generate the untwisted blocks
\(\cA_j\), including \(\cA_0\). The \emph{support} of an entry counts
the blocks containing it. Block \(j\) uses exactly the entries of
support greater than \(j\).
\end{definition}
By Kuznetsov's reconstruction rule (Lemma~\ref{lem:firstblock}),
support is the first positive twist admitting a nonzero derived
map to the first block. In \eqref{eq:main} it is one for \(Z_I\)
and \(N\) for \(B_O\).

\begin{definition}[Height and entrance]\label{def:height}
Rotate a line about zero. The \emph{height} of \(S_I\) is its signed
distance from the line. An \emph{entrance} is a pair \((s,I)\)
where this distance becomes positive,
\[
 h_I(t)=\re(e^{-2\pi\ii t/N}S_I),\qquad h_I(s)=0<h'_I(s).
\]
A direction \(a\) is \emph{generic} if \(a,a-N/2\notin\Z\) and
projection at \(a\) separates the distinct points of
\(\{0\}\cup\{S_I:I\in\cI\}\).
\end{definition}
Each nonzero sum enters once per turn. Since \(h_{I+1}(t+1)=h_I(t)\),
each orbit outside \(\cZ\) has a unique entrance with \(a<s<a+1\)
for generic \(a\). A zero sum stays on the line. The sign of the
crossing records the onset of decay of a hemisphere period
(Appendix~\ref{sec:physics}). Figure~\ref{fig:line} shows the sums
on \(\Gr(3,5)\), writing \(013\) for \(\{0,1,3\}\), for example.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.25cm,y=1.25cm,line cap=round,line join=round,
                    font=\footnotesize,>=stealth]
 \begin{scope}
  \clip (0,0) circle (2.35);
  \begin{scope}[rotate=9]
   \fill[sea!10] (0,-2.4) rectangle (2.4,2.4);
   \draw[sea,thick] (0,-2.4)--(0,2.4);
  \end{scope}
 \end{scope}
 \draw[black!25] (0,0) circle (2.35);
 \begin{scope}[rotate=9]
  \draw[->,sea,thick] (0,0)--(.75,0);
 \end{scope}
 \draw[->,sea] (99:2.6) arc (99:122:2.6);
 \foreach \lab/\ang in {012/72,123/144,234/216,034/288,014/0}{
   \fill[ink] (\ang:1.618) circle (1.9pt);
   \node[ink,anchor=\ang+180,inner sep=2.5pt] at (\ang:1.618) {\(\lab\)};
 }
 \foreach \lab/\ang in {013/36,124/108,023/180,134/252,024/324}{
   \node[clay,anchor=\ang+180,inner sep=1.2pt,outer sep=2.6pt,fill=white,
         fill opacity=.8,text opacity=1] at (\ang:.618) {\(\lab\)};
   \fill[clay] (\ang:.618) circle (1.9pt);
 }
 \draw[black!50] (-.07,0)--(.07,0) (0,-.07)--(0,.07);
\end{tikzpicture}
\caption{The sums \(S_I\) on \(\Gr(3,5)\), in two free orbits
rotated by \(\zeta\) under \(I\mapsto I+1\). The shaded half-plane
has positive height at \(T=1/8\), with the arrow perpendicular to
the line. As \(T\) increases the line turns counterclockwise, and
each sum enters when the line passes it.}\label{fig:line}
\end{figure}

The integers in \((t-N/2,t+N/2]\) form a \emph{strip}, one lift
of each residue. Write \(I^t=\{q_1>\dots>q_k\}\) for the lift of
\(I\) in this strip. With \(\cU\) the tautological subbundle, put
\[
 \lambda_i=q_i-k+i,\qquad E_I^t=\Sch^\lambda\cU^\vee,\qquad
 \cP_t=\ang{E_J^t:h_J(t)>0}.
\]
Here \(\Sch^\lambda\) is the Schur functor, extended to dominant
integral weights by determinant twists. The \(E_I^t\) form a twist
of Kapranov's collection \cite{Kap}, with \(E_{I+1}^{t+1}=E_I^t(1)\).
At an entrance, right mutation of \(E_I^s\) through \(\cP_s\)
preserves their joint span and kills all maps from the new object
to \(\cP_s\) (Definition~\ref{def:projections}). The result can
require a complex of Schur bundles (Lemma~\ref{lem:gr38}).

\begin{definition}[Spectral generators]\label{def:generators}
Project through the strictly higher bundles and shift,
\[
 A_I^t=\RR_{\ang{E_J^t:h_J(t)>h_I(t)}}E_I^t,\qquad
 \rho_k(I,t)=\frac{\ell}{N}\sum_{q\in I^t}(q-t),\qquad
 \widetilde A_I^t=A_I^t[-\floor{\rho_k(I,t)}].
\]
Fix generic \(a\). For \(O\) off \(\cZ\) take its entrance \((s,I)\)
in \((a,a+1)\). Project zero labels at \(a\),
\begin{equation}\label{eq:introgen}
 B_O=\widetilde A_I^s,\qquad Z_J=\widetilde A_J^a\quad(J\in\cZ).
\end{equation}
Order the \(B_O\) by increasing \(s\), then by increasing \(h'_I(s)\).
Write \(\cB_a=\ang{B_O}\) and \(\cR_a=\ang{Z_J:J\in\cZ}\).
\end{definition}
Remaining ties are completely orthogonal. The shift compensates for
changes of endpoint convention and respects Grassmannian duality
(Theorem~\ref{thm:duality}). The polarization twists by \(\cO_X(1)\)
and projects back to \(\cR_a\) by left mutation through \(\cB_a\).

On \(\Gr(3,5)\) both orbits lie off zero, so \(w=2\) and \(\cR=0\).
The sums of \(013\) and \(012\) have arguments \(\pi/5\) and
\(2\pi/5\), so the entrances occur at \(1/4\) and \(3/4\) modulo
one. Up to twist the two possible blocks are
\(\ang{\cO,\cU^\vee}\), which is Fonarev's block, and
\(\ang{\cU,\cO}\) (Lemma~\ref{lem:gr35}).

We can recognize the block without computing the mutations.
Compare the positive bundles at the two ends of \((a,a+1)\).
Translating the lifts by one tensors by the determinant, so
\(\cP_a=\cP_{a+1}(-1)\). The terminology below comes from grade
restriction in gauge theory (\sectionref{sec:helices}). Here
the inverse twist tests maps of fiber degree \(-1\) on the
punctured Pl\"ucker cone (Remark~\ref{rem:fiber}).

\begin{definition}[Categorical grade restriction rule]\label{def:grade}
Fix generic \(a\) and put \(T=a+1\).
An object \(E\in\cD\) passes grade restriction at \(T\) if
\[
 E\in\cP_T,\qquad
 \RHom_X(E,F(-1))=0\quad\text{for every }F\in\cP_T.
\]
\end{definition}
It suffices to test \(F=E_J^T\) with \(h_J(T)>0\) in every
cohomological degree. The bundles of \emph{nonnegative} height at
\(T\) span the first block of another Lefschetz decomposition.
Kuznetsov's reconstruction of the second block from the first
(Lemma~\ref{lem:firstblock}) and the strictly positive test above
both recover \(\cB_a\) (\sectionref{sec:restriction}). By
Corollary~\ref{cor:grade} its objects are exactly those staying
in \(\cP_t\) from \(T\) to \(a+N/2\).

\subsection{Enlarging the block}
In the mirror picture motivating \cite[Conjecture~1.12]{KSold},
the thimbles attached to free orbits of critical points generate
the rectangle. The quantum spectrum conjecture reserves the entire
zero fiber for the residual category. Every short orbit lies over
zero, but a free orbit can also lie there. Such an orbit can be
moved into the rectangle.

Fix a generic \(a\) and take \(\cB=\cB_a\) and \(Z_I\) as in \eqref{eq:introgen}.

\begin{introthm}[Enlarging the rectangle]\label{thm:enlarge}
The rectangular blocks containing \(\cB\) are exactly
\[
 \cA_S=\ang{(Z_I)_{I\in S},\cB},
\]
where \(S\subset\cZ\) contains at most one representative of each
free orbit and no point of a short orbit. The residual category
of \(\cA_S\) is the sum of the summands in \eqref{eq:main} outside
the selected orbits. The block obtained by selecting every free
orbit in \(\cZ\) can be chosen \(\Aut(X)\)-invariant.
\end{introthm}

Kuznetsov \cite[Conjecture~3.8]{Kuz} asks for a rectangular Lefschetz
collection whose residual category is generated by \(R_{k,N}\)
completely orthogonal objects. Here \(R_{k,N}\) counts the points
in short orbits (Corollary~\ref{cor:short}). Theorem~\ref{thm:enlarge}
proves this conjecture by selecting every free orbit in \(\cZ\).
Every width between \(w\) and the number of free orbits occurs.
More generally, Proposition~\ref{prop:marks} classifies the
Lefschetz first blocks contained in \(\ang{\cR,\cB}\) by marking
points on the orbits over zero.

Consider \(\Gr(5,12)\), singled out by Kuznetsov
\cite[Example~3.7]{Kuz}. All \(792\) labels have period twelve
since \(5\) and \(12\) are coprime. The vertices of the triangle
\(\{0,4,8\}\) and the endpoints of the diameter \(\{1,7\}\)
each sum to zero. The twelve translates of their union exhaust
\(\cZ\) (Corollary~\ref{cor:five}). Of the \(66\) free orbits,
\(65\) therefore contribute to the spectral block. The remaining
orbit gives twelve completely orthogonal residual objects.
Adjoining any one of them gives a full rectangle of width \(66\).
The gap between the two widths is unbounded even for coprime pairs.

Kuznetsov and Smirnov \cite[Conjecture~3.10]{KSold} ask for
completely orthogonal generators of the residual category of
Fonarev's prescribed rectangle \cite{Fon}. It uses the minimal
upper-triangular diagram in each free orbit and is full for
coprime \(k,N\)
\cite[Corollary~3.7]{KSold}. For prime \(k\) dividing \(N\) they
obtain the predicted orthogonal objects up to a possible phantom
category, which they rule out for \(k=3\)
\cite[Theorem~3.13 and Proposition~A.1]{KSold}.
Theorem~\ref{thm:enlarge} proves an existence statement. The
question for the prescribed block remains separate. On
\(\Gr(2,7)\) even identical supports can give
inequivalent blocks (\sectionref{sec:planes}).

Fonarev's survey \cite[p.~823 and Theorem~2.24]{FonSurvey} announces
a full Lefschetz decomposition, attributed there to unpublished work,
that assigns support \(|O|\) to the lexicographically minimal diagram
in each orbit \(O\). It states that the resulting rectangle has
maximal width. Every free orbit, including those over zero,
contributes one generator to this rectangle. In
Theorem~\ref{thm:main} a free orbit over zero contributes instead
\(N\) completely orthogonal residual objects. Adjoining one of them
to \(\cB\) for each such orbit gives a block of the same width as
Fonarev's (Theorem~\ref{thm:enlarge}). The next theorem proves that
this width is maximal among all admissible rectangular blocks and
gives sharp lower bounds for the partial sums of the block ranks of
every Lefschetz decomposition.

\begin{introthm}[Optimal ranks]\label{thm:ranks}
Let \(\mathfrak O\) be the set of grading orbits in \(\cI\).
For every Lefschetz decomposition into admissible blocks, put
\(r_j=\operatorname{rank}K_0(\cA_j)\). Without any assumption of
exceptional generators,
\begin{equation}\label{eq:ranks}
 \sum_{j=0}^{n-1}r_j\ \ge\ \sum_{O\in\mathfrak O}\min(n,|O|)
 \qquad(1\le n\le N).
\end{equation}
The minimum of \(r_0\) is \(|\mathfrak O|\). At this minimum
all the inequalities are equalities, so
\(r_j=\#\{O\in\mathfrak O:|O|>j\}\).
The maximum width of a rectangular block is the number of free orbits.
In particular, a full rectangle of length \(N\) exists exactly
when \(\gcd(k,N)=1\).
\end{introthm}

Marking one point on each orbit over zero in
Proposition~\ref{prop:marks} attains all the bounds at once
and gives a first block minimal under inclusion.
The proof assigns a subset of the spectrum to every admissible
subcategory by specializing its projection in equivariant
\(K\)-theory. Twisting translates the subset, so a Lefschetz
decomposition cuts each orbit into consecutive strings.

The bound also controls first blocks that are not spectral. If
\(r_0=|\mathfrak O|\), every first block of a Lefschetz
decomposition contained in \(\cA_0\) differs from \(\cA_0\) by an
admissible subcategory with vanishing \(K_0\)
(Corollary~\ref{cor:phantom}). Fonarev's minimal upper-triangular
basis \cite[Theorem~4.3]{Fon} has one entry per orbit. Wherever it
is full, for instance for \(k=3\) \cite[Proposition~A.1]{KSold},
this proves Fonarev's minimality conjecture \cite[Conjecture~4.6]{Fon}
up to such phantom subcategories.

On \(\Gr(4,10)\) a nontrivial stabilizer must have order two.
The ten unions of two diameters form two orbits of length five,
leaving twenty free orbits. Thus the least possible \(r_0\) is \(22\)
and the greatest width is \(20\), although
\(\binom{10}4=210\) is divisible by \(10\).

\subsection{Why the projections fit together}\label{sec:why}
Rotating the line never separates two labels with the same sum.
On \(\Gr(3,6)\), for example, \(S_{\{0,1,4\}}=S_{\{0,2,5\}}=1\)
by cancellation of opposite pairs. The labels lie in different
orbits since no nontrivial rotation fixes \(1\).
To distinguish them we compare Kapranov bundles in opposite
directions. Borel--Weil--Bott and the Weyl inequalities force the
mixed morphism matrix to be triangular by height, with no maps
between distinct labels at the same height. On the diagonal the
cohomology is concentrated in one degree. Only then do we use
unimodularity of the Euler form to conclude that each diagonal
complex is a single shifted line.

For any nonzero \(F\) set
\[
 M_F(v)=\max\{h_J(v):\RHom(F,E_J^v)\ne0\}.
\]
The diagonal calculation lets us follow every maximizing label
even when an integer leaves the strip. Locally \(M_F\) is a maximum
of sinusoids, so its derivative can only jump upwards. For
\(F=A_I^T\) the endpoint values on \([T-N/2,T]\) sum to zero.
Every switch to a steeper sinusoid would raise the final value,
since the two curves cannot meet again in less than a half-turn.
Thus the unique initial maximizer forces \(M_F=h_I\) throughout.
Tracking the maps at this height
separates the twelve labels over zero on \(\Gr(5,12)\).

Overlapping half-turns give semiorthogonality. To prove generation
we first consider the entrances in \((t-N/2,t)\). Every nonzero
\(F\in\cP_t\) satisfies \(M_F(t-N/2)<0<M_F(t)\). At the start of
the positive interval containing \(t\), we find an entrance object
receiving a nonzero derived map from \(F\). This rules out every
nonzero object of their left orthogonal in \(\cP_t\), proving
generation. Combining opposite half-turns with the zero
level gives the full decomposition.

\subsection{Stokes data and hemisphere periods}\label{sec:helices}
Kuznetsov and Smirnov \cite[Remark~1.14]{KSold} ask how their
conjecture relates to the Stokes phenomenon of the quantum connection.
Cotti, Dubrovin and Guzzetti \cite[Remark~5.16]{CDG}
single out the case of zero or coincident eigenvalues. On
\(\Gr(5,12)\), for example, the exponential factor \(1\) alone
cannot distinguish the twelve residual generators.

For complex Grassmannians, Galkin, Golyshev and Iritani
\cite[Theorem~6.1.1]{GGI} obtain an asymptotic basis by mutations
of Kapranov's collection. Cotti and Varchenko
\cite[Theorems~9.17, 9.19 and 9.23]{CV} give explicit equivariant
Stokes bases by the Satake correspondence.
In the Gamma framing the classes of our projections \(A_I^a\)
give the asymptotic basis at a single phase, up to signs
(Theorem~\ref{thm:gamma}). The leading idempotent has label
\(k-1-I\), even for coincident eigenvalues.

The exterior power construction gives a second way to compute
these projections. At the level of classes one takes minors of
the projective space basis. To perform the corresponding mutations
on objects one must first bring certain pairs together. Vanishing
of the Euler pairing does not justify these exchanges, since maps
in different degrees can cancel. Lemma~\ref{lem:weights} proves
the required vanishing in every degree. The resulting sequence
of mutations gives the objects \(A_I^a\) themselves
(Proposition~\ref{prop:braid}).

Which entries give the Lefschetz decomposition? Keep the zero
labels for \(\cR_a\). For the repeated block take the entries
that cross into the positive half-plane in one grading step,
\[
 \cB_a=\ang{A_I^a:h_I(a)<0<h_I(a+1)} .
\]
Their Pl\"ucker twists supply the remaining blocks. One Stokes
matrix with the signs of the heights marked determines both
subspaces on classes and the action of the residual polarization
(Corollary~\ref{cor:stokesblocks}).

In the mirror description of helices by Hori, Iqbal and Vafa
\cite[\S7.2, pp.~70--71]{HIV}, parallel rays from the critical
values rotate. As two rays exchange order, the Picard--Lefschetz
action agrees up to sign with mutation on Chern characters.
Our entrances compare each value with zero and generally select
columns at different phases. These generators can differ from
those in the display while spanning the same block.
The difficulty is to prove vanishing
of derived maps between these choices and their twists, in every
degree. Proposition~\ref{prop:sort} passes from the entrance
collection to the common phase by mutations in \(\cD\).

Why compare with zero? In Gu and Sharpe's proposed Grassmannian
mirror \cite[\S4]{GS}, the critical value at \(I\) is the
\(c_1(X)\)-value \(N e^{-\pi\ii(k-1)/N}S_I\). In the
two-dimensional \(\mathcal N=(2,2)\) \(\SU(k)\) theory with
\(N\) fundamentals of common twisted mass \(m\ne0\), the Coulomb
equations of Hori and Tong \cite[\S3]{HT} give
\[
 \sigma_j=m+v\zeta^j\quad(j\in I),\qquad
 0=\sum_{j\in I}\sigma_j=km+vS_I .
\]
The trace constraint fixes the scale \(v\) precisely off zero.
Translating \(I\) leaves the unordered solution unchanged.
Hori and Tong \cite[\S3 and Table~1]{HT} obtain one massive vacuum
per nonzero orbit and Witten index \(w\) \cite{Witten}. For five
colors and twelve flavors this predicts width \(65\) although
width \(66\) is possible.

The same trace constraint introduces a Fourier variable in the
hemisphere integral. Our starting point was the non-abelian
contour problem for hemisphere partition functions of Eager, Hori,
Knapp and Romo \cite[\S\S2.3, 3.9--3.10]{EHKR}, which extends the
relation between convergence and the grade restriction rule found
by Hori and Romo \cite[\S6]{HR} and Herbst, Hori and Page
\cite[\S7]{HHP}. At the arithmetic progression of masses in
Appendix~\ref{sec:physics}, the continued determinant for a strip
bundle has exponential factor of modulus \(e^{-Nrh_I(t)}\), with
\(r\) the radial variable. Absolute convergence is equivalent to
\(h_I(t)>0\). This suggests mutating at the onset of decay.
Adding one to all lifts rotates \(S_I\) by \(\zeta\) and
multiplies the character by the determinant, trivial on \(\SU(k)\).
For \(k=2\) and odd
\(N\ge5\) a full turn of entrances recovers the lists of
\cite[(7.189)--(7.190)]{EHKR} (\sectionref{sec:planes}).

\subsection{Guide to the paper}
Sections~\ref{sec:input}--\ref{sec:dual} prove
Theorems~\ref{thm:main}, \ref{thm:enlarge} and~\ref{thm:ranks} and
Corollary~\ref{cor:KS} independently of Gamma conjecture~II and
the physical motivation.
Sections~\ref{sec:sort}--\ref{sec:phases} identify the
Stokes columns and the two blocks. The rest of
Section~\ref{sec:orders} treats changes of direction and exterior
mutations. Section~\ref{sec:examples}
tests Schur bundles and counts residual orbits.
Appendix~\ref{sec:physics} derives the moving line from hemisphere decay.

\section{The spectrum and the exceptional collections}\label{sec:input}

The residues in \(I\) determine a spectral point. Lifting them
to integers gives a bundle in a twist of Kapranov's collection.
This section collects the conventions and the two facts about
these bundles that we use: the morphism spaces in a strip and a
criterion for generation by a subcollection.

\subsection{The quantum spectrum}\label{sec:quantum}
Write \(X=\Gr(k,V^\vee)\), \(\dim V=N\), with tautological
subbundle \(\cU\) and quotient \(\cQ=(V^\vee\otimes\cO_X)/\cU\).
The Fano index of \(X\) is \(N\). In the small quantum ring set the
Novikov parameter equal to one, and denote its spectrum by \(\QS_X\).
The map \(\kappa:\QS_X\to\mathbb A^1\) is defined by \(c_1(X)\).
The Siebert--Tian presentation, in the form of
\cite[Remark~3.3 and Lemma~3.7]{Rietsch}, identifies \(\QS_X\)
with the scheme of monic factorizations
\begin{equation}\label{eq:factor}
 P(x)Q(x)=x^N-(-1)^{k-1},\qquad \deg P=k,\quad\deg Q=\ell .
\end{equation}
Indeed the elementary symmetric functions of the roots of \(P\)
are the Chern classes of \(\cU^\vee\).
If the roots are \(x_i\), the complete symmetric functions
are given by
\(c_{-t}(\cU^\vee)^{-1}=\prod_i(1-x_i t)^{-1}=\sum_{j\ge0}\mathsf h_j(x)t^j\).
The relations \(\mathsf h_j=0\) for \(\ell<j<N\) and \(\mathsf h_N=(-1)^{k-1}\)
kill the coefficients of degrees \(\ell+1,\ldots,N\) in
\((1-(-1)^{k-1}t^N)\prod_i(1-x_i t)^{-1}\). These \(k\) consecutive
zeros force all later coefficients to vanish by the recurrence
from the denominator. The resulting polynomial is \(t^\ell Q(1/t)\).
Conversely the factorization gives the relations.

The polynomial on the right has simple roots. At a factorization the
tangent equation \(\dot P Q+P\dot Q=0\) forces \(P\mid\dot P\) and
\(Q\mid\dot Q\), hence both variations vanish. Thus the scheme is
reduced. Put \(\epsilon=\epsilon_k=e^{-\pi\ii(k-1)/N}\) and label the roots of
\(P\) by \(\epsilon\zeta^j\), \(j\in I\). Then
\begin{equation}\label{eq:kappa}
 \kappa(I)=N\epsilon S_I,\qquad
 \QS_X^\circ=\kappa^{-1}(0)=\cZ,\qquad
 \QS_X^\times=\cI\setminus\cZ .
\end{equation}
We index by geometric points, fixing an embedding of
\(\mathbb Q(e^{\pi\ii/N})\) in \(\bk\) for the labels.
All inequalities refer to the complex polygon of \eqref{eq:sums}. A generator of \(\mu_N\) acts by
\(I\mapsto I+1\). For coincident values see \cite[\S4]{Cotti}.

\begin{lemma}[Duality on the spectrum]\label{lem:specdual}
Let \(X'=\Gr(\ell,V)\) and let \(\sigma:X\to X'\) send a subspace to
its annihilator. The induced isomorphism of small quantum cohomology
maps the point of \(\QS_X\) labeled \(I\) to the point of
\(\QS_{X'}\) labeled \(I^c-k\).
\end{lemma}
\begin{proof}
The map \(\sigma\) pulls the dual tautological bundle on \(X'\) back
to \(\cQ\). At the subset \(L\) of roots of \(x^N=(-1)^{k-1}\),
the convention \(c_t(\cU^\vee)=\prod_{x\in L}(1+xt)\) gives
\(c_t(\cU)=\prod_{x\in L}(1-xt)\). The tautological sequence
gives \(c_t(\cU)c_t(\cQ)=1\) in degrees below \(N\), where
quantum corrections vanish. Thus \(c_t(\cQ)\) is the truncation of
\(\prod_{x\in L}(1-xt)^{-1}\) in degrees at most \(\ell\). For the
full set \(\Omega\) of roots,
\(\prod_{x\in\Omega}(1-xt)=1-(-1)^{k-1}t^N\).
The truncation is therefore \(\prod_{x\in\Omega\setminus L}(1-xt)\),
and the roots on \(X'\) are \(-(\Omega\setminus L)\). Our phase
choice gives \(-\epsilon_k/\epsilon_\ell=\zeta^{-k}\), so they carry
the labels \(I^c-k\).
\end{proof}

\subsection{Conventions for projections}\label{sec:conventions}
For admissible subcategories and mutations we refer to
Bondal and Kapranov \cite[\S1]{BK}.
Angle brackets denote the smallest thick triangulated subcategory
containing the listed objects or subcategories. When these are
semiorthogonal in the listed order, the brackets denote a
semiorthogonal decomposition of that subcategory. In a
semiorthogonal decomposition all maps from later to earlier
entries vanish in every degree. We write
\(\cA^\perp=\{Y:\RHom(\cA,Y)=0\}\) and
\(\opp{\cA}=\{Y:\RHom(Y,\cA)=0\}\).
Thus for admissible \(\cA\) we have
\(\cD=\ang{\cA^\perp,\cA}=\ang{\cA,\opp{\cA}}\).
Spans of exceptional subcollections are admissible.

\begin{lemma}[Kuznetsov {\cite[Lemmas~2.17(i) and 2.18(i)]{KuzLD}}]
\label{lem:firstblock}
In a Lefschetz decomposition with untwisted blocks \(\cA_j\),
for \(1\le j<N\) one has
\[
 \ang{\cA_i(i):0\le i\le j}=\ang{\cA_0(i):0\le i\le j},\qquad
 \cA_j=\{E\in\cA_{j-1}:\RHom_X(E(j),\cA_0)=0\}.
\]
\end{lemma}
The second formula recovers the blocks successively \cite[Remark~2.3]{Fon}.

\begin{definition}[Mutations]\label{def:projections}
For admissible \(\cA\) define the mutations of \(F\) by the triangles
\[
 \RR_{\cA}F\longrightarrow F\longrightarrow A,\qquad
 A'\longrightarrow F\longrightarrow\LL_{\cA}F,
 \qquad A,A'\in\cA,
\]
with \(\RR_{\cA}F\in\opp{\cA}\) and
\(\LL_{\cA}F\in\cA^\perp\).
\end{definition}
Right mutation kills maps \emph{to} \(\cA\) and identifies the
quotient by \(\cA\) with \(\opp{\cA}\). Left mutation kills maps
\emph{from} \(\cA\). We use these conventions inside admissible
subcategories as well.

For a full exceptional collection \((E_i)\), its dual \((D_i)\)
is indexed by \(\RHom(E_i,D_j)=\delta_{ij}\bk\) and taken in
reverse order. We use filtrations by successive cones with factors
\begin{equation}\label{eq:filtrations}
 \RHom(E_i,F)\otimes D_i,\qquad
 \RHom(F,D_i)^\vee\otimes E_i,
\end{equation}
respectively. In particular, for any set \(J\) of indices,
\begin{equation}\label{eq:dualortho}
 \ang{E_i:i\in J}^{\perp}=\ang{D_i:i\notin J}.
\end{equation}
The forward inclusion follows from the first filtration and
the converse from duality. The second filtration likewise gives
\(F\in\ang{E_i:i\in J}\) exactly when \(\RHom(F,D_i)=0\)
for \(i\notin J\). Hence two subcollection spans intersect in the
span of their common entries.

We take orthogonals and
quotients in the ordinary derived category. For linearized objects
we keep the full \(\GL(V)\)-action on morphisms. If \(\RHom(F,-)\)
kills a subcategory, it factors through the quotient by that subcategory.
To retain characters for linearized \(F\), apply it directly to the
filtration triangles. Evaluation and coevaluation are equivariant,
and the discarded terms give zero complexes.

\subsection{Strips of integers}
The dual tautological sequence reads
\[
 0\longrightarrow\cQ^\vee\longrightarrow V\otimes\cO_X
       \longrightarrow\cU^\vee\longrightarrow0 .
\]
Put \(\Delta=\det V\), \(\cO(1)=\det\cU^\vee\),
\(\omega=2\pi/N\) and \(H=N/2\). For \(t\in\R\) set
\begin{equation}\label{eq:h}
 h_I(t)=\re(e^{-\ii\omega t}S_I),\qquad
 h_I(t\pm H)=-h_I(t),\qquad h_{I+1}(t+1)=h_I(t).
\end{equation}
\begin{definition}[Strip, cut and lift]\label{def:strip}
A \emph{strip} \(A\) at \(t\) consists of \(N\) consecutive integers in
\([t-H,t+H]\). At a \emph{cut} \(t-H\in\Z\) there are two choices.
For \(m=\min A\) and \(I^t=\{q_1>\dots>q_k\}\subset A\) lifting \(I\), put
\begin{equation}\label{eq:bundle}
 \lambda_i=q_i-k+i,\qquad
 \alpha_i=\lambda_i-m,\qquad
 E_I^t=\Sch^\lambda\cU^\vee=\cO(m)\otimes\Sch^\alpha\cU^\vee .
\end{equation}
\end{definition}
Crossing a cut to the right replaces \(m\) by \(m+N\) in the strip,
keeping \(I\) fixed. The convention in \sectionref{sec:generators}
selects the new strip.
The \(\alpha\)'s run through the partitions in the \(k\times\ell\)
rectangle. To see the diagram directly, write the omitted integers
as \(\bar q_1<\dots<\bar q_\ell\). Of the \(q_i-m\) integers below \(q_i\),
exactly \(k-i\) are in the lift. Thus
\[
 \alpha_i=\#\{j:\bar q_j<q_i\},\qquad
 \alpha_j^{\mathsf T}=\#\{i:q_i>\bar q_j\}.
\]
Read the path in Figure~\ref{fig:lifts} from the lower left.
Up steps select the lifts and right steps omit the \(\bar q_j\)
\cite[\S3.1]{Fon}. Translating the label by one in a fixed strip
rotates the word of steps to the right. Moving the strip one place
to the right with the label fixed rotates the word to the left.

\begin{figure}[htbp]
\centering
\ytableausetup{boxsize=15.7pt,boxframe=.3pt}
\begin{tikzpicture}[x=16pt,y=16pt,font=\footnotesize,
                    every node/.style={inner sep=0pt,outer sep=0pt}]
 \foreach \x/\rows/\cols/\strip/\bundle in {
    0/{1,0,-2}/{-3,-1}/{[-3,1]}/{\cU(-1)},
    9/{1,0,-2}/{-1,2}/{[-2,2]}/{\cU(-1)},
    18/{3,1,0}/{-1,2}/{[-1,3]}/{\cU^\vee}}{
   \begin{scope}[shift={(\x,0)}]
    \ifnum\x=0
     \node[black!50] at (1,1.5)
       {\ydiagram[*(ink!24)]{2,2,1} *[*(white)]{2,2,2}};
     \draw[ink,semithick] (0,0)--(1,0)--(1,1)--(2,1)--(2,3);
    \else\ifnum\x=9
     \node[black!50] at (1,1.5)
       {\ydiagram[*(ink!24)]{1,1} *[*(white)]{2,2,2}};
     \draw[ink,semithick] (0,0)--(0,1)--(1,1)--(1,3)--(2,3);
    \else
     \node[black!50] at (1,1.5)
       {\ydiagram[*(ink!24)]{2,1,1} *[*(white)]{2,2,2}};
     \draw[ink,semithick] (0,0)--(1,0)--(1,2)--(2,2)--(2,3);
    \fi\fi
    \foreach \entry [count=\row] in \rows
      \node[ink] at (-.71,3.5-\row) {\(\entry\)};
    \foreach \entry [count=\col] in \cols
      \node at (\col-.5,3.55) {\(\entry\)};
    \node at (.72,-.79) {\(\strip,\qquad\bundle\)};
   \end{scope}
 }
 \draw[->,ink] (3.1,1.5)--(6.25,1.5) node[midway,above=4pt] {\(t=-1/2\)};
 \draw[->,ink] (12.1,1.5)--(15.25,1.5) node[midway,above=4pt] {\(t=1/2\)};
\end{tikzpicture}
\caption{The label \(013=\{0,1,3\}\) on \(\Gr(3,5)\).
Shade a box when its row label exceeds its column label.
The first cut replaces the omitted integer \(-3\) by \(2\),
changing the diagram but preserving the bundle. The second
replaces the selected \(-2\) by \(3\) (\sectionref{sec:gr35}).}\label{fig:lifts}
\end{figure}

\subsection{The two Kapranov filtrations}\label{sec:kapranov}
\begin{theorem}[Kapranov {\cite{Kap}, \cite[Theorem~1.1]{BLV},
\cite[Theorem~2.6]{FonSurvey}}]\label{thm:kapranov}
In any strip the \(E_I^t\) in increasing order of
\(|\alpha|\), with arbitrary order at ties, form a full exceptional
collection with dual
\begin{equation}\label{eq:dual}
 D_I^t=\cO(m)\otimes\Sch^{\alpha^{\mathsf T}}\cQ^\vee[|\alpha|].
\end{equation}
For shapes \(\alpha,\beta\) in the rectangle the morphisms are
\begin{equation}\label{eq:samestrip}
 \RHom(\Sch^\alpha\cU^\vee,\Sch^\beta\cU^\vee)
             \simeq \Sch^{\beta/\alpha}V
\end{equation}
in degree zero, with zero on the right unless \(\alpha\subseteq\beta\).
\end{theorem}

We will need the characters of the morphism spaces and the
filtrations with their \(\GL(V)\)-actions.
For \(\Sch^\lambda\cU^\vee\otimes\Sch^\mu\cQ^\vee\) the
Borel--Weil--Bott rule \cite{Bott} uses the list
\[
 (\lambda_i+N-i)_{i=1}^k,\quad(\mu_j+\ell-j)_{j=1}^{\ell}.
\]
A repetition gives zero. Otherwise sort into decreasing order
and subtract \((N-1,\ldots,0)\) to obtain the highest weight on
\(V\). The number of inversions is the unique cohomological degree.

\begin{proof}[Equivariant form of Theorem~\ref{thm:kapranov}]
For a constituent of highest weight \(\gamma\) in
\((\Sch^\alpha\cU^\vee)^\vee\otimes\Sch^\beta\cU^\vee\),
the row bounds of Fonarev \cite[Lemma~2.10]{Fon} and Doyle
\cite[Lemma~3.6]{Doyle} give \(\gamma_k\ge\beta_k-\alpha_1\ge-\ell\)
after a determinant twist. If \(\gamma_k<0\), then \(\gamma_k+\ell\)
repeats one of \(\ell-1,\ldots,0\). Otherwise tensor--Hom
adjunction gives multiplicity \(c^\beta_{\alpha\gamma}\) by
Littlewood--Richardson. This proves \eqref{eq:samestrip},
also relatively on a Grassmann bundle by local trivialization.

Kapranov's theorem in the form of \cite[Theorem~2.6]{FonSurvey}
gives fullness and \(\RHom(E_I^t,D_J^t)=\delta_{IJ}\bk\) with
the shift in \eqref{eq:dual}. The diagonal line is equivariantly
trivial since scalars act trivially. For a linearized \(F\), the
successive evaluation and coevaluation maps giving
\eqref{eq:filtrations} are equivariant when we use the full
morphism complexes as coefficients. The remainder vanishes by
ordinary fullness, since forgetting the action detects zero objects.
Thus the classes \([E_I^t]\) span \(K_0^{\GL(V)}(X)\) over the
representation ring by the second filtration. Pairing with the
duals gives independence. The same argument without the action
gives a basis of \(K_0(X)\) over \(\Z\).
\end{proof}

\begin{lemma}[Completion in a strip]\label{lem:completion}
Let \(Q=\{q_1>\cdots>q_k\}\subset\Z\) and define \(E(Q)\) by
\eqref{eq:bundle}, allowing the \(q_i\) to lie outside the strip
\(L\) at \(t\). Then
\[
 \RHom(E(Q),D_J^t)\ne0\quad\Longleftrightarrow\quad Q\cap L\subseteq J^t.
\]
Thus a subcollection of the \(E_J^t\) generates \(E(Q)\) exactly
when it includes every completion of \(Q\cap L\) to a \(k\)-subset of \(L\).
\end{lemma}
\begin{proof}
Put \(m=\min L\). The first Bott list consists of \(N-1+m-q\)
for \(q\in Q\). For the omitted integers \(\bar q_j\) of \(J^t\)
and its shape \(\beta\), the second consists of
\(\ell-j+\beta_j^{\mathsf T}=N-1+m-\bar q_j\).
Thus a repetition occurs exactly when \(Q\) contains an omitted
integer. Now apply the second filtration in \eqref{eq:filtrations}.
\end{proof}

\begin{definition}[Height thresholds]\label{def:threshold}
For \(c\in\R\) put
\begin{equation}\label{eq:threshold}
 \cC_t(\ge c)=\ang{E_I^t:h_I(t)\ge c},\qquad
 \cC_t(>c)=\ang{E_I^t:h_I(t)>c},\qquad
 \cP_t=\cC_t(>0).
\end{equation}
\end{definition}
The two filtrations in \eqref{eq:filtrations} let us work with
these subcategories in either collection. For example, the first
expresses an object right orthogonal to \(\cC_t(\ge c)\) in terms
of the \(D_I^t\) with \(h_I(t)<c\). For an object of
\(\cC_t(\ge c)\), the second filtration has factors only at
heights at least \(c\), with coefficients determined by maps
to the corresponding duals.

\begin{lemma}[Weyl inequalities]\label{lem:weyl}
If \(\gamma\) is the highest weight of a constituent of the tensor
product of two irreducible \(\GL_k\)-representations of highest
weights \(\eta,\mu\), then
\begin{align*}
 \gamma_{i+j-1}&\le\eta_i+\mu_j &&(i+j\le k+1),\\
 \gamma_{i+j-k}&\ge\eta_i+\mu_j &&(i+j>k).
\end{align*}
\end{lemma}
\begin{proof}
After determinant twists we may take partitions. Start with
\(\lambda=(\eta_i,\ldots,\eta_k,0^{i-1})\). Prepending the
removed rows one at a time in reverse order, dropping a final
zero each time, adds horizontal strips by interlacing. Thus by
Pieri, \(\Sch^\eta\) occurs in \(\Sch^\lambda\) tensored with
the \(i-1\) symmetric powers of degrees \(\eta_{i-1},\ldots,\eta_1\).
Tensor first with \(\Sch^\mu\). Every constituent \(\Sch^\nu\)
of \(\Sch^\lambda\otimes\Sch^\mu\) satisfies
\(\nu_j\le\lambda_1+\mu_j=\eta_i+\mu_j\)
by \cite[Lemma~2.10]{Fon}, \cite[Lemma~3.6]{Doyle}.
Each subsequent Pieri step \(\alpha\to\beta\) has
\(\beta_{r+1}\le\alpha_r\). Hence \(\gamma_{i+j-1}\le\nu_j\)
for some such \(\nu\). Dualizing gives the lower bound.
\end{proof}

\section{Opposite directions}\label{sec:antipodal}

At a cut we can compare both choices of lift with a single strip
in the opposite direction. Reversing the sign of the height
turns the condition \(h_I(t)<c\) on the
dual collection into \(h_I(t-H)>-c\) on the opposite strip.
We show that the \(D_I^t\) and the \(E_I^{t-H}\) with these labels
span the same subcategory. To do so we filter \(E_J^{t-H}\) at \(t\)
and identify the terms of greatest height.

\begin{theorem}[Antipodal calculation]\label{thm:bott}
Choose the strips at \(t\) and \(t-H\) independently. Then
\begin{equation}\label{eq:bott}
 \RHom(E_I^t,E_J^{t-H})\ne0
 \quad\Longrightarrow\quad I=J\quad\text{or}\quad h_I(t)<h_J(t).
\end{equation}
If \(b\) entries of \(I^t\) move down by \(N\) in the lift at \(t-H\), then
\begin{equation}\label{eq:diagonal}
 \RHom(E_I^t,E_I^{t-H})\simeq \Delta^{-b}[-b\ell].
\end{equation}
\end{theorem}

\begin{proof}
Nonzero cohomology forces a matching of the two lifts. Each target
row lies between its source and the center \(t\), after translation
by a period if necessary. On the diagonal the matching also
determines the cohomological degree.

Let \(q_1>\cdots>q_k\) and \(r_1>\cdots>r_k\) be the two lifts.
The tensor product computing the morphisms has factors with highest
weights on \(\cU^\vee\)
\[
 \eta_i=-q_{k+1-i}+i-1,\qquad \mu_j=r_j-k+j .
\]
Suppose that a constituent of highest weight \(\gamma\) has nonzero
cohomology. Subtracting \(\ell\) from all entries of the shifted
Bott list, one compares \(\gamma_i+k-i\) with \(-1,\ldots,-\ell\).
Thus for some \(0\le e\le k\),
\begin{equation}\label{eq:gap}
 \gamma_e\ge e-k,\qquad \gamma_{e+1}\le e-N,
\end{equation}
where an inequality at a missing index is omitted.

For \(j\le e\) apply the upper bound of Lemma~\ref{lem:weyl}
with \(i=e+1-j\). For \(j>e\) apply the lower bound with
\(i=k+e+1-j\). Together with \eqref{eq:gap} these give
\begin{equation}\label{eq:match}
 \begin{aligned}
  0&\le\gamma_e+k-e     &&\le r_j-q_{k-e+j} &&(1\le j\le e),\\
  0&\ge\gamma_{e+1}+N-e &&\ge r_j+N-q_{j-e} &&(e<j\le k).
 \end{aligned}
\end{equation}
This pairs the first \(e\) target rows with the last \(e\) source
rows and matches the remaining rows in order.
Since \(q\in[t-H,t+H]\) and \(r\in[t-N,t]\), each matched pair
\((q,r)\) satisfies
\[
 t-H\le q\le r\le t
 \qquad\text{or}\qquad
 t\le r+N\le q\le t+H .
\]
Since \(\cos(\omega x)\) decreases strictly on \([0,H]\), we have
\(\cos(\omega(r-t))\ge\cos(\omega(q-t))\),
with equality precisely for \(r=q\) or \(r=q-N\), respectively.
Summing gives \(h_J(t)\ge h_I(t)\). Equality forces all matched
residues to agree, hence \(I=J\). This proves \eqref{eq:bott},
including both choices at cuts.

\smallskip
\noindent\emph{The diagonal.}
Fix \(I=J\). For every nonsingular constituent, equality in
\eqref{eq:match} gives
\[
 -bN=\sum_j r_j-\sum_i q_i=-(k-e)N.
\]
Thus \(k-e=b\). In sorting the Bott list, each of these \(b\)
entries crosses all \(\ell\) complementary entries and there
are no other inversions. The entire diagonal morphism complex is
therefore concentrated in degree \(b\ell\), if nonzero.

Write \(\chi=\sum_p(-1)^p\dim\operatorname{Ext}^p\).
The two collections give integral bases of \(K_0(X)\) by
\sectionref{sec:kapranov}. In the original exceptional order the
Euler matrix of the first collection is unitriangular.
Changing the second argument to the opposite strip multiplies
it on the right by a change of basis over \(\Z\), of determinant
\(\pm1\). Order both bases by increasing \(h_I(t)\), breaking ties
in the same way. The mixed matrix is upper triangular by
\eqref{eq:bott}. Writing \(b_I\) for the number \(b\) above,
concentration gives
\[
 \prod_I \dim\operatorname{Ext}^{b_I\ell}(E_I^t,E_I^{t-H})
 =\left|\det\bigl(\chi(E_I^t,E_J^{t-H})\bigr)_{I,J}\right|=1 .
\]
Thus each factor is one. On the resulting line a scalar \(z\)
in \(\GL(V)\) acts by \(z^{\sum r_j-\sum q_i}=z^{-bN}\).
As every character of \(\GL(V)\) is a power of \(\Delta\),
the line is \(\Delta^{-b}\). This proves \eqref{eq:diagonal}.
\end{proof}

\begin{proposition}[Dual thresholds and change of strip]\label{prop:threshold}
The categories in \eqref{eq:threshold} are independent of the
strip at a cut. For any \(c\in\R\) one has
\begin{align}
 \cC_t(\ge c)^\perp&=\cC_{t-H}(>-c),\label{eq:antiweak}\\
 \cC_t(>c)^\perp&=\cC_{t-H}(\ge -c).\label{eq:antistrict}
\end{align}
Translation by one twists both filtrations by \(\cO(1)\).
At a cut only lifts using the old bottom integer change. For
these lifts, in \(\cC_t(\ge h_I(t))/\cC_t(>h_I(t))\) one has
\begin{equation}\label{eq:cut}
 E_I^{\rm new}\simeq E_I^{\rm old}\otimes\Delta[\ell].
\end{equation}
\end{proposition}

\begin{proof}
Apply the first filtration in \eqref{eq:filtrations} at \(t\)
to \(E_J^{t-H}\). All factors have \(h_I(t)\le h_J(t)\).
At equality there is precisely one factor, namely
\(D_J^t\otimes\Delta^{-b}[-b\ell]\). We show
\begin{equation}\label{eq:dualfil}
 \ang{E_J^{t-H}:h_J(t)\le c}=\ang{D_J^t:h_J(t)\le c}
\end{equation}
by induction over the finitely many heights at \(t\), from the
smallest upwards. Suppose \eqref{eq:dualfil} holds below the height
\(c=h_J(t)\). The remaining factors of \(E_J^{t-H}\) lie in this
common lower span. Hence modulo the lower span, \(E_J^{t-H}\) and
\(D_J^t\otimes\Delta^{-b}[-b\ell]\) are isomorphic, and each span
at height \(c\) contains the generators of the other. The same
induction gives the strict version of \eqref{eq:dualfil}. Put \(v=t-H\)
and \(c=h_J(v)\). Lower heights at \(t\) are higher heights at
\(v\), so the surviving factor gives
\begin{equation}\label{eq:duallevel}
 E_J^v\simeq D_J^t\otimes\Delta^{-b}[-b\ell]
 \quad\text{in }\cC_v(\ge c)/\cC_v(>c).
\end{equation}
Here \(b\) counts downward moves from \(t\) to \(v\). The line
records the coefficient in the linearized filtration.

Combining \eqref{eq:dualfil} with \eqref{eq:dualortho} gives
\eqref{eq:antiweak} and \eqref{eq:antistrict}. Holding the opposite
strip fixed gives the same right orthogonals for both choices at a
cut, hence the same thresholds by admissibility. Translating the
strip and all labels by one increases each \(\lambda_i\) by one.

For \eqref{eq:cut} put \(m=t-H\) and fix a strip at
\(T=t+H=m+N\). It contains its center \(m+N\) and excludes \(m\).
Compare both lifts at \(t\) with the same \(D_I^T\) by
\eqref{eq:duallevel}. If the old lift contains \(m\), reaching it
from \(T\) requires the extra move \(m+N\mapsto m\). Thus
\(b_{\rm old}=b_{\rm new}+1\), and in the common quotient
\[
 E_I^{\rm new}\simeq D_I^T\otimes\Delta^{-b_{\rm new}}[-b_{\rm new}\ell]
        \simeq E_I^{\rm old}\otimes\Delta[\ell].\qedhere
\]
\end{proof}

\section{Derived morphisms through a half-turn}\label{sec:support}

The generators in \eqref{eq:introgen} are projected at different
times. To compare two of them, fix the source at time \(T\) and
vary the collection of targets. At \(T\) the projection kills
maps to all higher targets. At \(T-H\) the antipodal calculation
gives a corresponding vanishing. This section controls the
intermediate times, when the targets can change both their order
and their lifts.

\subsection{Projection to a height}
For a label \(I\) set
\begin{equation}\label{eq:proj}
 A_I^t=\RR_{\cC_t(>h_I(t))} E_I^t,\qquad
 A_I^t\longrightarrow E_I^t\longrightarrow U_I^t,\qquad
 U_I^t\in\cC_t(>h_I(t)).
\end{equation}
The \(A_I^t\) in decreasing order of height form a full exceptional
collection, with the Kapranov order retained at ties. To see this,
start in Kapranov order and let \(c\) be the lowest height.
Move the higher bundles to the left. Whenever a bundle \(F\)
of height \(>c\) meets an entry \(E\) of height \(c\) immediately
to its left, replace \((E,F)\) by \((F,\RR_F E)\).
Each exchange preserves exceptionality and the full span.

The entries of height \(c\) now form the last part of the list,
in their original relative order. Each is left orthogonal to
the higher bundles and maps to its original bundle with cone in
their span. These two properties characterize \(A_I^t\) in
\eqref{eq:proj}. The higher bundles are still unchanged and in
Kapranov order. Repeat the same step inside their span
\(\cC_t(>c)\), leaving the last part fixed. This proves the
assertion by induction on the number of heights and gives, at
each level \(c\),
\begin{equation}\label{eq:layers}
 \cC_t(\ge c)=\ang{\cC_t(>c),\ (A_I^t)_{h_I(t)=c}}.
\end{equation}
In particular \eqref{eq:cut} holds for the projected objects as
an isomorphism in \(\cD\), since they represent the quotient in
the left orthogonal of its kernel.

\subsection{A maximum of sinusoids}
For any nonzero object \(F\in\cD\) define
\begin{equation}\label{eq:maximum}
 M_F(v)=\max\{h_J(v):\RHom(F,E_J^v)\ne0\}.
\end{equation}
The set is nonempty by fullness. We call a label active if the
corresponding morphism complex is nonzero.

At and above the maximum we can compute maps to a projection
using the original bundle. If \(h_J(v)\ge M_F(v)\), the cone \(U_J^v\)
in \eqref{eq:proj} lies strictly above the maximum. Hence
\(\RHom(F,A_J^v)\simeq\RHom(F,E_J^v)\).
Above the maximum both sides vanish. At the maximum we need to
know which of the labels at that height are active. For example,
if \(M_F(v)=0\), every label in \(\cZ\) has the required height,
even if only one of them is active.

A cut can change the active set only below the maximum. A label
that becomes active there must catch up with a maximizer before
it can affect \(M_F\). We can therefore study the changes of
slope of \(M_F\) without following the entire active set.

\begin{lemma}[Maxima over a half-turn]\label{lem:maximum}
At every \(v\), including a cut, \(M_F\) is locally the maximum of
a fixed finite set of the functions \(h_J\). In particular it is
continuous and its one-sided derivatives satisfy
\begin{equation}\label{eq:positive}
 \delta_F(v):=M_F'(v+)-M_F'(v-)\ \ge\ 0 .
\end{equation}
At a cut \(v_0\) the morphism complexes to all labels
of height \(M_F(v_0)\) agree on the two sides up to the line
and shift of \eqref{eq:cut}.
For every \(T\),
\begin{equation}\label{eq:sine}
 \omega\bigl(M_F(T)+M_F(T-H)\bigr)
  =\sum_{T-H<\xi<T}\delta_F(\xi)\sin\bigl(\omega(T-\xi)\bigr)\ge0 ,
\end{equation}
where the sum runs over the finitely many \emph{switches}, the
points \(\xi\) with \(\delta_F(\xi)>0\). Equality holds
exactly when a single sinusoid gives \(M_F\) on the half-turn.
\end{lemma}

\begin{proof}
Between consecutive cuts the active labels are constant. At a cut the
value is intrinsic because \(M_F(v_0)\le c\) is equivalent to
\(F\in\opp{\cC_{v_0}(>c)}\). Put \(\mu=M_F(v_0)\). The functor
\(\RHom(F,-)\) kills \(\cC_{v_0}(>\mu)\), so \eqref{eq:cut}
transports the morphisms to \emph{every} label at height \(\mu\).
Thus the active labels at the maximum are the same on both sides.
Labels of smaller height may become active at the cut. By finiteness
they stay below the common maximizers in a neighborhood of \(v_0\).
Thus locally \(M_F\) is the maximum over this fixed set of maximizers.
Among their slopes the left derivative is the smallest and the
right derivative the largest, giving \eqref{eq:positive}.

There are only finitely many cuts and crossings of distinct
sinusoids in a half-turn. At a switch \(\xi\) the new sinusoid
minus the old one vanishes at \(\xi\) and has slope
\(\delta_F(\xi)\) there. Their difference at \(T\) is therefore
\(\delta_F(\xi)\sin(\omega(T-\xi))/\omega\).
The initial sinusoid takes the value \(-M_F(T-H)\) at \(T\).
Adding the differences gives \eqref{eq:sine}. Every interior
switch contributes strictly positively.
\end{proof}

For example, on \(\mathbf P^1\) the cut at \(0\) replaces
\(\cO(-1)\) by \(\cO(1)\). The sequence
\(0\to\Delta\otimes\cO(-1)\to V\otimes\cO\to\cO(1)\to0\)
gives the shift in \eqref{eq:cut} modulo \(\ang{\cO}\).
For \(F=\cO\) the changed label becomes active below the maximum,
since \(\cO(1)\) has sections and \(\cO(-1)\) is acyclic. It becomes
the maximizer half a unit later. Indeed \(M_F(v)=|\cos(\pi v)|\)
on \([0,1]\), with a switch at \(1/2\).

\begin{theorem}[Maximal height on a half-turn]\label{thm:support}
For every \(T\) and \(I\), and either strip at an endpoint,
\begin{equation}\label{eq:support}
 M_{A_I^T}(v)=h_I(v)\qquad(T-H\le v\le T).
\end{equation}
At \(v=T\), if \(\RHom(A_I^T,E_J^T)\ne0\) and
\(h_J(T)=h_I(T)\), then \(h'_J(T)\ge h'_I(T)\).
For \(S_J=S_I\) one has
\begin{equation}\label{eq:equalvalues}
 \RHom(A_I^T,A_J^T)\simeq\RHom(A_I^T,E_J^T)
     \simeq\delta_{IJ}\bk .
\end{equation}
Here the objects at \(T\) in \eqref{eq:equalvalues} use the same
strip.
\end{theorem}

\begin{proof}
Write \(F=A_I^T\), \(h=h_I(T)\), and \(v_0=T-H\).
At \(T\), \eqref{eq:proj} and exceptionality give
\(M_F(T)=h\). At \(v_0\) all targets of height \(>-h\)
are right orthogonal to \(F\) by \eqref{eq:antiweak}.
For targets of height exactly \(-h\), \eqref{eq:antistrict}
shows that the term \(U_I^T\) in \eqref{eq:proj} has zero
morphisms to them. Theorem~\ref{thm:bott} therefore gives
\[
 M_F(v_0)=-h,\qquad
 \{J:h_J(v_0)=-h,\ \RHom(F,E_J^{v_0})\ne0\}=\{I\}.
\]
Thus even among labels with the same complex sum, only \(I\) is
active at the maximum at \(v_0\).

Since \(I\) is the unique initial maximizer, \(M_F=h_I\) just to
the right of \(v_0\). Even a label that becomes active at a later
cut can overtake \(h_I\) only if there is an interior switch.
The endpoint values sum to zero, so \eqref{eq:sine} excludes
every such switch (Figure~\ref{fig:trapping}). This proves
\eqref{eq:support}.

At \(T\) the left derivative of a maximum is the smallest derivative
among the active labels attaining it. This gives the derivative
inequality, also at cuts by Lemma~\ref{lem:maximum}.

It remains to transport the vanishing for individual labels.
If \(S_J=S_I\)
then \(h_J=h_I\) throughout. The complex \(\RHom(F,E_J^v)\)
is constant between cuts, and at each cut it changes only by
\eqref{eq:cut}, since all higher targets are killed. The initial
vanishing for \(J\ne I\) therefore persists to \(T\).
Equation \eqref{eq:proj} for \(J\) gives the comparison with
\(A_J^T\). For \(J=I\) the result follows from exceptionality.
\end{proof}

\begin{corollary}[Morphisms along a half-turn]\label{cor:contact}
Let \(T-H\le v<T\) and let \(b=b(I;v,T)\) count the lifts of
members of \(I\) that increase by \(N\) from the chosen strip at
\(v\) to the one at \(T\). If \(h_J(v)\ge h_I(v)\), then
\begin{equation}\label{eq:contact}
 \RHom(A_I^T,A_J^v)\simeq\RHom(A_I^T,E_J^v)
                \simeq\delta_{IJ}\Delta^{-b}[-b\ell].
\end{equation}
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:support}, \(F=A_I^T\) is left orthogonal
to all targets of height strictly greater than \(h_I(v)\). This gives the first
isomorphism by \eqref{eq:proj} and proves the strict case.

At \(v=T-H\), equality was treated in the proof of
Theorem~\ref{thm:support}. At an interior point an active
\(h_J\) touching the smooth maximum \(h_I\) has the same derivative,
since it remains active on both sides by Lemma~\ref{lem:maximum}.
It follows that \(S_J=S_I\), since
\begin{equation}\label{eq:rotated}
 e^{-\ii\omega v}S_J=h_J(v)+\ii h'_J(v)/\omega.
\end{equation}
Thus the only remaining case has \(h_J=h_I\) throughout the
interval. At \(T\) the morphism complex is \(\delta_{IJ}\bk\)
by \eqref{eq:equalvalues}. Transport the target back to \(v\).
Every backward cut affecting the label contributes
\(\Delta^{-1}[-\ell]\) by \eqref{eq:cut}, since \(F\) kills higher
levels. This gives \eqref{eq:contact}, including either choice at
an endpoint.
\end{proof}

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.04cm,y=1cm,>=stealth,line cap=round,
                    line join=round,font=\footnotesize]
 \begin{scope}
  \draw[->,black!45] (-.48,0)--(4.72,0) node[right,black] {\(v\)};
  \draw[black!30,densely dashed] (0,-1.40)--(0,1.53)
                                (4.2,-1.40)--(4.2,1.53);
  \draw[ink,thick,domain=0:4.2,samples=80]
      plot (\x,{-.75*cos(180*\x/4.2)+.65*sin(180*\x/4.2)});
  \draw[clay!65,densely dotted,domain=0:1.89,samples=40]
      plot (\x,{-.75*cos(180*\x/4.2)+.65*sin(180*\x/4.2)
                 +.55*sin(180*(\x/4.2-.45))});
  \draw[clay,thick,dashed,domain=1.89:4.2,samples=50]
      plot (\x,{-.75*cos(180*\x/4.2)+.65*sin(180*\x/4.2)
                 +.55*sin(180*(\x/4.2-.45))});
  \fill[ink] (0,-.75) circle (1.8pt) node[left] {\(-h\)};
  \fill[ink] (4.2,.75) circle (1.8pt) node[right] {\(h\)};
  \fill[clay] (1.89,.5247) circle (1.7pt);
  \fill[clay] (4.2,1.2932) circle (1.8pt) node[right] {\(>h\)};
  \node[above,fill=white,inner sep=1.4pt] at (0,.11) {\(T-H\)};
  \node[below,fill=white,inner sep=1.4pt] at (4.2,-.10) {\(T\)};
  \node[ink] at (3.07,.49) {\(M_F=h_I\)};
  \node[clay] at (2.28,1.46) {\(h_J\)};
  \node[font=\small] at (2.10,-1.81) {Theorem~\ref{thm:support}};
 \end{scope}
 \begin{scope}[xshift=6.67cm]
  \fill[clay!11] (2.05,-.73) rectangle (4.25,.89);
  \draw[clay,densely dashed] (3.15,-.73)--(3.15,.89);
  \draw[sea,very thick] (.25,.61)--(4.25,.61);
  \draw[ink,very thick] (2.05,-.45)--(6.05,-.45);
  \draw[sea,thick,fill=white] (.25,.61) circle (1.8pt)
       node[left=1.5pt,black] {\(s\)};
  \draw[sea,thick,fill=white] (4.25,.61) circle (1.8pt)
       node[right=1.5pt,black] {\(s+H\)};
  \draw[ink,thick,fill=white] (2.05,-.45) circle (1.8pt)
       node[left=1.5pt,black] {\(v-H\)};
  \draw[ink,thick,fill=white] (6.05,-.45) circle (1.8pt)
       node[right=1.5pt,black] {\(v\)};
  \fill[clay] (3.15,.61) circle (1.8pt) (3.15,-.45) circle (1.8pt);
  \node[clay,fill=clay!11,inner sep=2pt] at (3.15,.08) {\(u\)};
  \node[sea] at (3.15,1.30)
   {\(M_{B_{s,I}}(u-H)<0\ \Longrightarrow\ B_{s,I}\in\cP_u\)};
  \node[ink] at (3.15,-1.10)
   {\(M_{B_{v,J}}(u)<0\ \Longrightarrow\ B_{v,J}\in\opp{\cC_u(\ge0)}\)};
  \node[font=\small] at (3.15,-1.81) {Proposition~\ref{prop:generate}};
 \end{scope}
\end{tikzpicture}
\caption{On the left, a switch to the dashed curve would give
\(M_F(T)>h\) by \eqref{eq:sine}, whereas the projection gives \(M_F(T)=h\).
On the right write \(B_{s,I}=A_I^s\) at an entrance.
For \(s<v<s+N\) the half-turns \((s,s+H)\) and
\((v-H,v)\) overlap. At any \(u\) in the shaded interval the two
tests give \(\RHom(B_{v,J},B_{s,I})=0\).}\label{fig:trapping}
\end{figure}

\section{The rectangle and the residual category}\label{sec:rectangle}

Fix a direction \(t\). Each label of positive height entered the
positive half-plane during the preceding half-turn. This gives
two objects for each such label, the bundle at \(t\) and the
projection of the bundle chosen at the entrance. We first show that the two
lists generate the same subcategory \(\cP_t\).

\subsection{Crossings and generation}
Each \(I\notin\cZ\) has one entrance \(s\) per period \(N\),
with \(h_I(s)=0<h'_I(s)\) and \(h_I>0\) on \((s,s+H)\).
For the unshifted projection at the entrance write
\begin{equation}\label{eq:entrance}
 B_{s,I}=A_I^s,\qquad B_{s+1,I+1}=B_{s,I}(1).
\end{equation}
Use the strip immediately to the right at cuts. The second equality
follows from \eqref{eq:bundle} and the twist property of the
filtration. Order the pairs by increasing \(s\), then by increasing
\(h'_I(s)\). The remaining ties have equal complex sum by
\eqref{eq:rotated}, so their order is immaterial.

\begin{proposition}\label{prop:generate}
The entrances in any open interval of length \(N\) form an
exceptional collection. For every real \(t\),
\begin{equation}\label{eq:positivegen}
 \cP_t=\ang{B_{s,I}:t-H<s<t}.
\end{equation}
\end{proposition}

\begin{proof}
Theorem~\ref{thm:support} gives two tests for an entrance on
the adjacent half-turns. Namely,
\begin{align}
 s<u<s+H &\ \Longrightarrow\ B_{s,I}\in\cP_u,
       \label{eq:after}\\
 s-H<u<s &\ \Longrightarrow\ B_{s,I}\in\opp{\cC_u(\ge0)}.
       \label{eq:before}
\end{align}
For \eqref{eq:after}, \(M_{B_{s,I}}(u-H)=h_I(u-H)<0\).
Hence \(B_{s,I}\) lies in
\[
 \opp{\cC_{u-H}(\ge0)}
   =\opp{(\cP_u^\perp)}=\cP_u
\]
by the strict identity \eqref{eq:antistrict} and admissibility.
For \eqref{eq:before} use \(M_{B_{s,I}}(u)=h_I(u)<0\) directly.

Given \(s<v<s+N\), the intervals \((s,s+H)\) and \((v-H,v)\)
meet. Choose \(u\) in their intersection as in
Figure~\ref{fig:trapping}. Applying \eqref{eq:after} to \(s\)
and \eqref{eq:before} to \(v\) gives \(\RHom(B_{v,J},B_{s,I})=0\).
For simultaneous entrances, maps to the projected object at height
zero are the same as maps to its original bundle. The derivative
inequality and \eqref{eq:equalvalues} give semiorthogonality in
the stated order.

Taking \(u=t\) in \eqref{eq:after} puts all entrances with
\(t-H<s<t\) in \(\cP_t\). For the reverse inclusion we show that
every nonzero \(F\in\cP_t\) admits a nonzero derived map to one
of these entrance objects. Their left orthogonal in \(\cP_t\)
then vanishes, which suffices by admissibility.

Since the positive targets generate \(\cP_t\), one has \(M_F(t)>0\). Also
\(M_F(t-H)<0\) by \eqref{eq:antistrict}. Let \(s\) be the left
endpoint of the component of \(\{v:M_F(v)>0\}\) containing
\(t\). Then
\[
 t-H<s<t,\qquad M_F(s)=0 .
\]
By Lemma~\ref{lem:maximum}, at least one active label \(I\)
attaining zero at \(s\) has \(h'_I(s)>0\). Indeed a sinusoid
with both value and derivative zero is identically zero, and
a negative derivative gives negative values just to the right.
Use the right strip if \(s\) is a cut. Now \(F\in\opp{\cP_s}\),
so the triangle \eqref{eq:proj} gives
\[
 \RHom(F,B_{s,I})\simeq\RHom(F,E_I^s)\ne0 .
\]
This proves generation.
\end{proof}

\subsection{A full turn}\label{sec:fullturn}
Fix a generic \(a\) as in Definition~\ref{def:height}.
Neither \(a\) nor \(a+H\) is a cut, and projection at \(a\)
separates the distinct complex sums and zero.
The excluded set is finite modulo \(N\) and is
invariant under translation by one.

\begin{remark}[Half-integral directions]\label{rem:half}
No direction in \(\tfrac12+\Z\) is generic. For odd \(N\) this is
the condition \(a-H\notin\Z\). For even \(N\), the reflection
\(q\mapsto1-q\) gives \(h_{1-I}(\tfrac12)=h_I(\tfrac12)\) with
\(S_{1-I}=\zeta\bar S_I\). If \(S_{1-I}=S_I\) for every \(I\), then
every \(e^{-\ii\omega/2}S_I\) is real. Replacing \(j\in I\) by
\(j+1\notin I\) changes \(S_I\) by \(\zeta^j(\zeta-1)\), so
\(\zeta^j\in\ii\R\) for every \(j\), which fails at \(j=0\).
Hence two distinct sums have equal heights at \(\tfrac12\), and
translation by one moves this to every point of \(\tfrac12+\Z\).
In particular the midpoint \(a+\tfrac12\) of a generic unit
interval \((a,a+1)\) is never a cut.
\end{remark}

Put
\begin{equation}\label{eq:block}
 \cB_a=\ang{B_{s,I}:a<s<a+1},\qquad
 Z_I^a=A_I^a\ (I\in\cZ),\qquad
 \cR_a=\ang{Z_I^a:I\in\cZ}.
\end{equation}
Here \(Z_I^a\) denotes the unshifted object. We normalize its
shift in \sectionref{sec:dual}.

At \(a\) the labels fall into three groups. The positive and
negative labels give the entrances in the two adjacent half-turns.
The labels of height zero never enter. To keep their projections
together at the beginning of the collection, we move the preceding
half-turn to the end by Serre duality.

\begin{proposition}\label{prop:rectangle}
There are full semiorthogonal decompositions
\begin{align}
 \cD&=\ang{\cP_a,\cR_a,\cP_{a+H}},\label{eq:middle}\\
 \cD&=\ang{\cR_a,\cB_a,\cB_a(1),\ldots,\cB_a(N-1)}.
         \label{eq:rect}
\end{align}
The \(Z_I^a\) are completely orthogonal. The collection in
\(\cB_a\) has exactly one entry for each nonzero orbit, and
\begin{equation}\label{eq:intersection}
 \cB_a=\cP_{a+1}\cap\opp{\cP_a}=\cP_{a+1}\cap\cP_{a+H}.
\end{equation}
\end{proposition}

\begin{proof}
By \eqref{eq:antistrict}, \(\cP_{a+H}^\perp=\cC_a(\ge0)\).
By \eqref{eq:layers} this is \(\ang{\cP_a,\cR_a}\).
This proves \eqref{eq:middle}, and \eqref{eq:equalvalues}
gives the orthogonality in \(\cR_a\).

Move \(\cP_a\) from the beginning to the end of
\eqref{eq:middle}. By Serre duality this replaces it by its image
under the inverse Serre functor \(F\mapsto F\otimes\omega_X^{-1}[-d]\),
which is \(\cP_a(N)=\cP_{a+N}\).
By Proposition~\ref{prop:generate} the last two subcategories
are now generated by the entrances in \((a,a+H)\) and
\((a+H,a+N)\), respectively. Since \(a\) is generic there is no
entrance at \(a+H\), and by translation none at any \(a+j\) for
\(j\in\Z\). The concatenated list is the single exceptional collection
on \((a,a+N)\) of Proposition~\ref{prop:generate}. For odd \(N\)
the joining point lies inside the middle unit interval and makes
no change to its order. Grouping into the intervals \((a+j,a+j+1)\) and using
\eqref{eq:entrance} gives \eqref{eq:rect}. Each nonzero orbit
has \(N\) entrances spaced one unit apart and thus contributes
one entry in each block.

Finally, in the list for \(\cP_{a+1}\) the entries preceding \(a\)
belong to \(\cP_a\) by \eqref{eq:after}. The remaining entries
form \(\cB_a\) and are left orthogonal to \(\cP_a\) by
\eqref{eq:before}, since \(H\ge1\). Taking the left orthogonal
of the first entries inside \(\cP_{a+1}\) gives
the first equality of \eqref{eq:intersection}. For the second,
every entrance with \(a<s<a+1\) satisfies \(s<a+H<s+H\),
hence lies in \(\cP_{a+H}\) by \eqref{eq:after}. Conversely
\(\cP_{a+H}\subset\opp{\cP_a}\) by \eqref{eq:middle}.
\end{proof}

\subsection{Polarization}
The induced polarization of the residual category in
\eqref{eq:rect} is \(\tau=\LL_{\cB_a}\circ(1)\)
\cite[Theorem~2.8]{KSold}. The following computation also proves
directly that this functor restricts to an autoequivalence.

\begin{proposition}\label{prop:polar}
For \(I\in\cZ\), let \(m\) be the bottom integer of the strip at \(a\), and put
\(c_I=1\) if \(m\bmod N\in I+1\) and \(c_I=0\) otherwise.
With the choices of \eqref{eq:block} one has
\begin{equation}\label{eq:shift}
 \tau Z_I^a\simeq Z_{I+1}^a\otimes\Delta^{c_I}[c_I\ell].
\end{equation}
After forgetting constant lines, \(\tau^p Z_I^a\simeq Z_I^a[pd/N]\)
on an orbit of length \(p\).
\end{proposition}

\begin{proof}
Set \(Y=Z_I^a(1)=A_{I+1}^{a+1}\). Twisting \eqref{eq:rect} shows
that \(Y\) is right orthogonal to \(\cB_a(j)\), \(1\le j\le N\).
In the triangle \(B\to Y\to\LL_{\cB_a}Y\) the first term belongs
to \(\cB_a\), hence is right orthogonal to \(\cB_a(j)\) for
\(1\le j<N\). It follows that \(\LL_{\cB_a}Y\in\cR_a\).
For \(J\in\cZ\), apply \(\RHom(-,Z_J^a)\) to this triangle.
Since \(B\) has no maps to \(Z_J^a\), we get
\begin{equation}\label{eq:testres}
 \RHom(\LL_{\cB_a}Y,Z_J^a)\simeq\RHom(A_{I+1}^{a+1},A_J^a)
       \simeq\delta_{I+1,J}\Delta^{-c_I}[-c_I\ell].
\end{equation}
Here both heights are zero, so the last isomorphism is
Corollary~\ref{cor:contact}. The interval has length one, at
most \(H\), and only the bottom residue \(m\) crosses a cut.
In the completely orthogonal category \(\cR_a\) these complexes
determine the object, with dual coefficients. This proves
\eqref{eq:shift}. A \(\bk\)-linear exact
functor permuting the mutually orthogonal exceptional generators
up to shifts is fully faithful on these generators and has generating
image. It is therefore an equivalence.

During \(N\) translations the tested residue occurs \(k\) times.
An orbit of length \(p\) repeats \(N/p\) times in that list, so its
total shift is \((pk/N)\ell\). Changing the shifts of individual
generators contributes a telescoping sum on each orbit.
\end{proof}

\subsection{Categorical grade restriction}\label{sec:restriction}
Put \(T=a+1\). In the entrance list for \(\cP_T\) we want to
keep just the last unit of time. By \eqref{eq:intersection} this
amounts to killing maps to \(\cP_a=\cP_T(-1)\). We explain why
the same inverse twist occurs in Kuznetsov's reconstruction of
the second block from the first.

For this purpose we need a first block that can be read off
before any mutations. Combine the first two terms of
\eqref{eq:middle} at \(T\) to obtain
\[
 \cA_0=\ang{\cP_T,\cR_T}=\cC_T(\ge0)
     =\ang{E_I^T:h_I(T)\ge0}.
\]
By \eqref{eq:positivegen} the remaining category \(\cP_{T+H}\)
is generated by the entrances in \((T,T+H)\). Each full unit
\((a+j,a+j+1)\) in this interval gives \(\cB_a(j)\) by
\eqref{eq:entrance}, starting at \(j=1\). For odd \(N\) the final
half-unit gives, after untwisting, the subcollection in
\((a,a+\tfrac12)\). Since \(\cB_a\subseteq\cP_T\), the untwisted
blocks are nested. This gives a full Lefschetz decomposition.

Apply Lemma~\ref{lem:firstblock} to its first block and compare with
\eqref{eq:intersection}, using \(\cP_T(-1)=\cP_a\).
\[
 \cA_0\cap\opp{(\cA_0(-1))}=\cA_1=\cB_a
    =\cP_T\cap\opp{(\cP_T(-1))}.
\]
Thus one may omit the zero layer from both source and targets
in this step. When \(\cZ\ne\varnothing\), omitting it from the
decomposition itself would lose \(\cR_T\).

Twisting by \(\cO(-1)\) can move targets outside the strip at
\(T\). A strip halfway between the two directions allows
us to compute the derived maps by complexes of ordinary bundle maps.

\begin{corollary}\label{cor:grade}
For generic \(a\) put \(T=a+1\) and \(v=a+\tfrac12\). Write \(\alpha_I\) for the diagram of
\(E_I^v\) in \eqref{eq:bundle}. For \(E\in\cP_T\) the following
conditions are equivalent.
\begin{enumerate}
\item \(E\in\cB_a\).
\item \(E\in\cP_t\) for all \(T\le t\le a+H\).
\item \(E\) passes grade restriction at \(T\), i.e.\
\(\RHom_X(E,F(-1))=0\) for all \(F\in\cP_T\).
\item \(\RHom_X(E,E_J^v)=0\) whenever \(h_J(a),h_J(T)>0\).
\end{enumerate}
For \(E=E_I^v\) with \(h_I(T)>0\), this means that no such
\(\alpha_J\) contains \(\alpha_I\).
\end{corollary}
\begin{proof}
By \eqref{eq:intersection} and \(\cP_T(-1)=\cP_a\), (1) and (3)
are equivalent and the endpoints in (2) suffice.
Every entrance in \((a,T)\) stays positive
throughout \([T,a+H]\), so (1) implies (2) by \eqref{eq:after}.

By Remark~\ref{rem:half}, \(v\) is not a cut, so its strip is
unique. We claim that \(\cP_u=\ang{E_I^v:h_I(u)>0}\) for \(u=a,T\).
Since \(|u-v|=1/2\), at most one integer crosses an endpoint
of the strip. Its distance modulo \(N\) from the antipode \(u+H\)
is at most \(1/2\), so its cosine at \(u\) is minimal. The minimum
is strict, since a tie would persist on adding the same \(k-1\)
other residues, contradicting genericity.

In either direction a completion in the other strip retains all
unchanged rows and can only replace this minimal cosine. Hence it
cannot decrease height at \(u\). Lemma~\ref{lem:completion} gives
both inclusions in the claim.

By \eqref{eq:filtrations} the common entries span
\(\cP_a\cap\cP_T=\ang{E_J^v:h_J(a),h_J(T)>0}\).
In the entrance list for \(\cP_T\), the entries before \(a\)
lie in this intersection and the rest form \(\cB_a\)
(Proposition~\ref{prop:rectangle}). Thus (4) forces \(E\) into
the last component \(\cB_a\), which conversely has no maps to
\(\cP_a\).

For \(E=E_I^v\) with \(h_I(T)>0\), condition (4) asks by
\eqref{eq:samestrip} that no \(\alpha_J\) with \(h_J(a),h_J(T)>0\)
contain \(\alpha_I\). In general, the bundles in the strip at \(v\)
form a strong exceptional collection by \eqref{eq:samestrip}. Hence
every \(E\in\cP_T\) is isomorphic to a bounded complex of sums of
the \(E_I^v\) with \(h_I(T)>0\), and (4) asks for the acyclicity of
finitely many complexes of ordinary bundle maps.
\end{proof}

Why use derived maps in (3)? On \(\Gr(3,5)\) at \(T=5/8\),
\(\cU^\vee\) belongs to \(\cP_T\) and has no ordinary maps to any
\(E_J^T(-1)\) with \(h_J(T)>0\). A single nonzero
\(\operatorname{Ext}^2\) excludes it (Lemma~\ref{lem:gr35}).

\section{Duality, automorphisms and rectangular enlargements}\label{sec:dual}
The decomposition \eqref{eq:rect} already has the required
blocks. To finish Theorem~\ref{thm:main} we choose shifts that
respect automorphisms. We then ask how far the first block can
shrink. For first blocks contained in \(\ang{\cR,\cB}\) we give
a classification by marks on the residual orbits. For arbitrary
first blocks we use equivariant \(K\)-theory to bound the ranks.

\subsection{Normalization and duality}

So far a shift of any generator has left both the decomposition
and the total shift around each residual orbit unchanged. To make
the collection itself invariant under automorphisms we must also
control the shifts of individual objects. At a fixed cut \(s\),
replacing one lift \(q\) by \(q+N\) shifts the projection by
\(\ell\) in the ordinary category and increases the sum of the
offsets \(q-s\) by \(N\). Subtracting the floor of \(\ell/N\)
times this sum cancels the shift. Since simultaneous translation
of the lifts and \(s\) preserves each offset, the correction
respects the Pl\"ucker twist.

For \(2\le k\le N-2\) and \(\cZ=\varnothing\), Hori's duality
\cite[(1.5)]{Hori} exchanges the massless \(\SU(k)\) and
\(\SU(N-k)\) theories. For all \(k,N\) we compare the construction
on \(X\) and on
\(X'=\Gr(\ell,V)\) via the annihilator isomorphism
\(\sigma:X\longrightarrow X'\). Primes denote the construction on
\(X'\), pulled back when indicated. The same correction makes
annihilator duality preserve the individual generators.

\begin{definition}[Normalized projections]\label{def:norm}
For a label \(I\) and \(s\in\R\), with \(I^s\) the lift in the
chosen strip at \(s\), put
\begin{equation}\label{eq:norm}
 \rho_k(I,s)=\frac{\ell}{N}\sum_{q\in I^s}(q-s),\qquad
 \widetilde A_I^s=A_I^s[-\floor{\rho_k(I,s)}].
\end{equation}
\end{definition}

\begin{theorem}[Normalization and annihilator duality]\label{thm:duality}
In the ordinary derived category the objects \(\widetilde A_I^s\)
are independent of the strip at a cut. For \(s\in\R\) put
\[
 s'=s+(\ell-k)/2,\qquad J=I^c-k\quad\text{in }\Z/N\Z .
\]
Then \(h_J(s')=h_I(s)\), using \eqref{eq:h} also for
\(\ell\)-subsets. For every \(c\in\R\),
\[
 \sigma^*\cC'_{s'}(\ge c)=\cC_s(\ge c),\qquad
 \sigma^*\cC'_{s'}(>c)=\cC_s(>c),
\]
and in the ordinary derived category
\begin{equation}\label{eq:normsym}
 \widetilde A_{I+1}^{s+1}\simeq\widetilde A_I^s(1),\qquad
 \sigma^*\widetilde A'{}_{J}^{s'}\simeq\widetilde A_I^s .
\end{equation}
\end{theorem}

\begin{proof}
Let \(T=s+H\) and take a strip \(A\) at \(T\) with bottom \(m\).
The complementary integers
\[
 J^{s'}=(A\setminus I^T)-k
\]
lie in the strip \(A-k\) at \(T-k=s'\). Their height is
\(-h_I(T)=h_I(s)\), since the sum over \(A\) is zero.
Write \(\bar q_1<\cdots<\bar q_\ell\) for the omitted integers of \(I^T\)
and \(\alpha\) for its diagram. In the decreasing lift of \(J\),
the integer \(\bar q_j-k\) occupies row \(\ell+1-j\). Its weight is
\[
 \mu_{\ell+1-j}=\bar q_j-k+1-j=m-\alpha_j^{\mathsf T},
\]
since exactly \(j-1\) omitted and \(k-\alpha_j^{\mathsf T}\)
selected integers lie below \(\bar q_j\). Thus
\(\mu=m\mathbf 1-\operatorname{rev}(\alpha^{\mathsf T})\),
where \(\operatorname{rev}\) reverses the entries.
Under \(\sigma\) the dual tautological bundle on \(X'\) pulls
back to \(\cQ\). The reversed negative weight gives
\(\Sch^{\alpha^{\mathsf T}}\cQ^\vee\) and the constant part
gives \((\det\cQ)^m=\Delta^{-m}\otimes\cO(m)\). Hence
\begin{equation}\label{eq:dualbundle}
 D_I^T=\Delta^m\otimes\sigma^* E'{}_{J}^{s'}[|\alpha|].
\end{equation}
Since \(h_J(s')=h_I(s)=-h_I(T)\), the dual filtration
\eqref{eq:dualfil} at \(T\) gives
\[
 \sigma^*\cC'_{s'}(\ge c)=\ang{D_I^T:h_I(T)\le-c}
   =\ang{E_I^s:h_I(s)\ge c}=\cC_s(\ge c),
\]
and likewise with strict inequalities.

Suppose \(b\) entries of \(I^T\) move down by \(N\) in going
to \(I^s\). In the quotient by higher levels, \eqref{eq:duallevel}
identifies \(E_I^s\) with \(D_I^T\otimes\Delta^{-b}[-b\ell]\).
By \eqref{eq:dualbundle} this reads
\[
 E_I^s\simeq \sigma^* E'{}_{J}^{s'}\otimes\Delta^{m-b}
                          [|\alpha|-b\ell]
 \quad\text{modulo }\cC_s(>h_I(s)).
\]
The higher spans agree under pullback, so projection to their
left orthogonal replaces the two bundles by the corresponding
projections. Solving for the pullback gives in \(\cD\)
\begin{equation}\label{eq:dualshift}
 \sigma^*A'{}_{J}^{s'}\simeq A_I^s\otimes\Delta^{b-m}
                                      [b\ell-|\alpha|].
\end{equation}

An upward cut increases \(\rho_k\) by \(\ell\) on the affected
labels, exactly compensating \eqref{eq:cut}. Simultaneous translation
of \(I,s\) by one leaves \(\rho_k\) unchanged. Finally
\begin{align*}
 \sum_{q\in I^s}(q-s)&=k(m-s)+k(k-1)/2+|\alpha|-Nb,\\
 \sum_{q\in J^{s'}}(q-s')&=\ell(m-s')+\ell(\ell-1)/2-|\alpha|.
\end{align*}
The difference of the two normalizations is therefore
\[
 \rho_\ell(J,s')-\rho_k(I,s)
 =b\ell-|\alpha|+\frac{k\ell}{N}
              \left(s-s'+\frac{\ell-k}{2}\right)
 =b\ell-|\alpha|.
\]
This integer is exactly the shift in \eqref{eq:dualshift}. Taking
floors thus gives \eqref{eq:normsym} after forgetting the constant line.
\end{proof}

\begin{corollary}[Duality of spectral blocks]\label{cor:dualblocks}
For generic \(a\) the direction \(a'=a+(\ell-k)/2\) is generic on
\(X'\), and the generators of Definition~\ref{def:generators} satisfy
\(\sigma^*\cB'_{a'}=\cB_a\) and \(\sigma^*\cR'_{a'}=\cR_a\), label by
label under \(I\mapsto I^c-k\).
\end{corollary}
\begin{proof}
Since \(a'-a=H-k\), neither \(a'\) nor \(a'-H=a-k\) is an integer.
The bijection \(I\mapsto J=I^c-k\) sends \(S_I\) to
\(S_J=-\zeta^{-k}S_I\), so it preserves distinctness and the zero
fiber, and Theorem~\ref{thm:duality} gives \(h_J(t+(\ell-k)/2)=h_I(t)\)
for all \(t\). Hence \(a'\) is generic, the entrances correspond with
their order, and \eqref{eq:normsym} matches the generators.
\end{proof}
For example the label \(013\) on \(\Gr(3,5)\), entering at \(-3/4\),
corresponds to \(14\) on \(\Gr(2,5)\), entering at \(-5/4\). The lifts
\(-1,1\) give \(\rho_2=3/2\), so the normalized generator is
\(\cU'{}^\vee(-1)[-1]\simeq\cU'[-1]\). It pulls back to
\(\cQ^\vee[-1]\), as we also compute directly in Lemma~\ref{lem:gr35}.

\subsection{The spectral decomposition}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
For each generic \(a\), the generators of \eqref{eq:introgen}
are the shifts of \eqref{eq:block} prescribed by \eqref{eq:norm}.
Explicitly, for the entrance \((s,I)\) of \(O\),
\[
 B_O=B_{s,I}[-\floor{\rho_k(I,s)}],\qquad
 Z_J=Z_J^a[-\floor{\rho_k(J,a)}]\quad(J\in\cZ).
\]
Thus \(\cB=\cB_a\) and \(\cR=\cR_a\) by
Proposition~\ref{prop:rectangle}. Individual
shifts preserve exceptionality, the generated subcategories and
the orbit shift of Proposition~\ref{prop:polar}.

More explicitly, put \(r_I=\rho_k(I,a)\). Translating the lifts
adds one to each entry and subtracts \(N\) once if \(c_I=1\).
Thus \(r_{I+1}=r_I+d/N-\ell c_I\), and \eqref{eq:shift} gives
in the ordinary category
\[
 \tau Z_I\simeq Z_{I+1}[\floor{r_I+d/N}-\floor{r_I}].
\]

Projective linear transformations preserve every entry, since the
construction is \(\GL(V)\)-equivariant. By the automorphism theorem
for Grassmannians \cite{Chow}, the only additional case is \(N=2k\)
with \(k\ge2\), where \(\Aut(X)\) is generated by \(\operatorname{PGL}(V)\)
and one outer automorphism \(\iota\). Choose a nondegenerate
symmetric form \(V\simeq V^\vee\) and compose the annihilator isomorphism
\(\sigma:X\to\Gr(k,V)\) with the induced isomorphism
\(\Gr(k,V)\simeq X\). The construction uses only the tautological
bundles and the labels, so it is compatible with this identification
up to constant lines, which are trivial in \(\cD\). Since \(\ell=k\),
Theorem~\ref{thm:duality} has \(s'=s\) and \(J=I^c-k=I^c+k\).
These labels have the same sum as \(I\), since \(S_{I^c}=-S_I\) and
\(\zeta^k=-1\). Thus \(\iota^*\) permutes the normalized generators
only within completely orthogonal groups, including for simultaneous
entrances, and invariance holds for every generic \(a\).

By Lemma~\ref{lem:specdual} the involution acts on the spectrum by
the same map \(I\mapsto I^c+k\), so the actions of \(\Aut(X)\) on the
summands of \(\cR\) and on \(\cZ\) agree.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:KS}]
The small quantum algebra at one is split semisimple by
\eqref{eq:factor}, so the determinant of its trace form in the
Schubert basis is nonzero there. Since the Novikov parameter \(q\)
has degree \(2N\), this determinant is a monomial \(cq^n\) on
the small quantum locus, so \(c\ne0\). By the divisor axiom the
big quantum product restricted to \(H^2(X)\) is the small product
with \(q=e^{t}\). Hence the discriminant of the big quantum product
is not identically zero. This is the generic semisimplicity
hypothesis in \cite[Conjecture~1.3]{KS}. By \eqref{eq:kappa} the
length of \(\QS_X^\times\) divided by the index equals \(w\).
Every localization on \(\QS_X^\circ\) has length one, and the
corresponding summand in \eqref{eq:main} is equivalent to
\(\Perf(\bk)\). The permutation of these summands is the action
of a generator of \(\mu_N\) by Proposition~\ref{prop:polar}.
Together with the automorphism assertion these are the three
claims of the conjecture.

Kuznetsov's formulation \cite[(13) and Conjecture~3.5]{Kuz} allows
any line bundle \(L\) with \(L^{\otimes m}\simeq\omega_X^{-1}\).
The Pl\"ucker bundle generates \(\operatorname{Pic}(X)\simeq\Z\),
so \(L\simeq\cO_X(r)\) with \(rm=N\). Group consecutive twists
in \eqref{eq:main} \(r\) at a time. This gives \(m\) twists of
\(\cB_L=\ang{\cB(j):0\le j<r}\) by \(L\), with the same residual
category. The new block has width \(rw=|\QS_X^\times|/m\).
Conjugating mutations by twists gives
\(\LL_{\cB_L}\circ(r)\simeq\tau^r\) on \(\cR\). Thus \(I\mapsto I+r\)
realizes the action of the generator \(\zeta^r\) of \(\mu_m\).
\end{proof}

\subsection{First blocks and rectangular enlargements}\label{sec:free}

The polarization turns a question about nested blocks into a
choice of starting points on each orbit over zero. From now on
\(\cB=\cB_a\) is the repeated block and the \(Z_I\) are the
normalized residual generators of \eqref{eq:introgen} for fixed generic \(a\).

\begin{proposition}[Marked orbits]\label{prop:marks}
The Lefschetz decompositions with
\(\cA_0\subseteq\ang{\cR,\cB}\) correspond bijectively to sets
of marks \(M\subseteq\cZ\) meeting every orbit in \(\cZ\).
The support of a mark is the distance to the next mark, counting
a full circuit for a single mark. Explicitly,
\[
 d_M(I)=\min\{r>0:I+r\in M\},\qquad
 \cA_j=\ang{(Z_I)_{I\in M,\ d_M(I)>j},\cB}.
\]
The first block is minimal under inclusion among all Lefschetz
first blocks exactly when each such orbit has one mark.
\end{proposition}
\begin{proof}
The condition on \(\cA_0\) is equivalent to
\(\cB\subseteq\cA_{N-1}\). In each decomposition the first
\(N-1\) terms span the twists of its first block by \(0,\ldots,N-2\).
For \(N=2\) this is immediate. For \(N>2\) apply
Lemma~\ref{lem:firstblock} with \(j=N-2\) to both the given
decomposition and \eqref{eq:rect}, whose first block is
\(\ang{\cR,\cB}\). Thus inclusion of first blocks gives
\[
 \ang{\cA_i(i):0\le i\le N-2}
 \subseteq\ang{\cR,\ \cB(i):0\le i\le N-2}.
\]
Taking left orthogonals reverses this inclusion and gives
\(\cB(N-1)\subseteq\cA_{N-1}(N-1)\).
Conversely, if \(\cB\subseteq\cA_{N-1}\), then \(\cA_0\)
lies in the common right orthogonal of \(\cB(j)\) for \(1\le j<N\),
which is \(\ang{\cR,\cB}\).

Write \(\mathcal W_j=\cA_j\cap\cB^\perp\). Then
\(\cA_j=\ang{\mathcal W_j,\cB}\), with the \(\mathcal W_j\)
nested in \(\cR\). Since \(\cB\) is a rectangular block with
residual category \(\cR\) and induced polarization \(\tau\), the
correspondence of Kuznetsov and Smirnov
\cite[Proposition~2.10]{KSold}, applied with \(\cB\) as the primitive
subcategory, identifies the Lefschetz decompositions of \(\cD\) with
\(\cB\subseteq\cA_{N-1}\) with the Lefschetz decompositions
\[
 \cR=\ang{\mathcal W_0,\tau\mathcal W_1,\ldots,
                    \tau^{N-1}\mathcal W_{N-1}} .
\]
To see how the polarization enters, move each \(\mathcal W_j(j)\)
left through \(\mathcal T_j=\ang{\cB(i):0\le i<j}\) in increasing
order of \(j\). Conjugating mutations by twists as in
\cite[(2.4)]{KSold} gives, for \(W\in\cR\),
\begin{equation}\label{eq:rotmutation}
 \LL_{\mathcal T_j}\bigl(W(j)\bigr)\simeq\tau^j W,\qquad
 \ang{\mathcal T_j,W(j)}=\ang{\tau^jW,\mathcal T_j}.
\end{equation}
These mutations are reversible. Indeed, for \(0\le i<j\)
Serre duality reduces \(\RHom(W(j),\cB(i))=0\) to
\(\RHom(\cB(i+N-j),W)=0\).

Every object of \(\cR\) splits as a sum of shifts of the \(Z_I\).
Thus each \(\mathcal W_j\) is generated by a subset \(M_j\subseteq\cZ\).
Since \(\tau\) translates labels, the displayed decomposition of
\(\cR\) holds exactly when the sets \(M_j+j\) partition \(\cZ\).
By nesting, each \(I\in M_0\) contributes a consecutive string
starting at \(I\). Disjointness and coverage force it to end just
before the next mark, and conversely these strings partition the orbits.

Intersecting with \(\cB^\perp\) identifies inclusion of first
blocks with inclusion of mark sets. Every smaller first block
still lies in \(\ang{\cR,\cB}\), proving minimality precisely
for one mark per orbit.
\end{proof}

One mark per orbit gives the supports of Fonarev's minimal
upper-triangular list \cite[Theorem~4.3]{Fon}. This determines
the shape without identifying the two bases.

\begin{proof}[Proof of Theorem~\ref{thm:enlarge}]
A rectangular block \(\cA\supseteq\cB\) is the last untwisted
block of a Lefschetz decomposition, obtained by adjoining its
residual category to the first copy of \(\cA\). In
Proposition~\ref{prop:marks} only marks of support \(N\)
contribute to this last block. These are precisely the sole
marks on free orbits.

Conversely, mark the chosen point on each selected orbit and
every point on the others in \(\cZ\). All blocks after the
first are \(\cA_S\) before twisting. By complete orthogonality
the first is \(\ang{\cR',\cA_S}\), with \(\cR'\) the sum over
the unselected orbits. This identifies the residual category.

For invariance it suffices to choose the representatives compatibly
with \(\iota(I)=I^c+k\) when \(N=2k\). This involution commutes
with translation. On a free orbit preserved by \(\iota\), the only
possible actions are translation by \(0\) or \(k\). The latter
would imply \(I=I^c\). Thus on each such orbit all points are fixed.
On two exchanged orbits choose exchanged representatives. This
proves the final assertion.
\end{proof}

\begin{corollary}\label{cor:short}
For any integer \(w'\) between \(w\) and the number of free orbits,
inclusive, there is a rectangle of width \(w'\) containing the
spectral rectangle, with a completely orthogonal residual collection.
At the upper endpoint the residual length is the number of points
in short orbits. In the notation of \cite[Conjecture~3.8]{Kuz} it is
\[
 R_{k,N}=-\sum_{\substack{e\mid\gcd(k,N)\\ e>1}}\mu(e)
                          \binom{N/e}{k/e}.
\]
Here \(\mu\) is the M\"obius function.
\end{corollary}
\begin{proof}
Choose \(w'-w\) free orbits in \(\cZ\). At the upper endpoint only
short orbits remain. A size-\(k\) subset fixed by the subgroup of
order \(e\) is a union of \(k/e\) of its cosets. M\"obius inversion
gives \(\sum_{e\mid\gcd(k,N)}\mu(e)\binom{N/e}{k/e}\) points
with trivial stabilizer \cite[Lemma~3.9]{KSold}. Subtract this
from \(\binom Nk\).
\end{proof}

\subsection{Ranks of arbitrary admissible blocks}\label{sec:ranks}

Polishchuk \cite{Pol} specializes the equivariant Euler form at
roots of unity to study exceptional collections. For an arbitrary
admissible subcategory we evaluate its equivariant projection twice.
At the identity we read off its ordinary rank. At the full set of
\(N\)-th roots of unity we can tell which coordinate lines it selects.
Its image has constant rank because it is a direct summand of
a finite free module over a domain.

Put \(G=\GL(V)\). Its representation ring \(R(G)\) is the ring
of symmetric Laurent polynomials over \(\Z\). Write \(\Perf^G(X)\)
for the category of \(G\)-equivariant perfect complexes.

\begin{lemma}[Equivariant projection]\label{lem:descent}
For any admissible \(\cA\subseteq\cD\) the objects of
\(\Perf^G(X)\) whose underlying objects belong to \(\cA\) form
a component \(\cA^G\) of a semiorthogonal decomposition
\[
 \Perf^G(X)=\ang{(\cA^\perp)^G,\cA^G}.
\]
Projection onto this component induces an \(R(G)\)-linear
idempotent on \(K_0^G(X)\) of constant rank
\(\operatorname{rank}K_0(\cA)\).
\end{lemma}
\begin{proof}
The sum of the strip bundles classically generates \(\cD\).
Its projections \(W,U\) to \(\cA^\perp,\cA\), respectively,
classically generate those components, since the projection
functors are exact and restrict to the identity on their images.
For the projections \(p:G\times X\to X\),
\(\pi:G\times X\to G\) and action \(a_X:G\times X\to X\), the
perfect complex
\[
 R\pi_*\bigl(p^*U^\vee\otimes a_X^*W\bigr)
\]
has fibers \(\RHom(U,g^*W)\) by proper base change. Its fiber
at the identity vanishes by semiorthogonality, so the complex
vanishes on a neighborhood of the identity. Since \(U,W\) generate
their components, \(g^*\cA^\perp\subseteq\cA^\perp\) there.
Intersecting the neighborhood with its inverse gives equality.
The stabilizer is open, hence all of the connected group \(G\)
(cf.\ \cite[\S3]{KO}).

Thus every fiber vanishes. Taking derived global sections gives
\(\RHom_{G\times X}(p^*U,a_X^*W)=0\).
Both pullbacks are exact and preserve direct summands. Extending
the vanishing to the thick span in each variable gives
\[
 \RHom_{G\times X}(p^*F,a_X^*F')=0
 \qquad(F\in\cA,\ F'\in\cA^\perp).
\]
This is Elagin's criterion for preservation of the decomposition
in families \cite[Proposition~5.3(1)]{El}. Since \(\bk\) has
characteristic zero, \(G=\GL(V)\) is linearly reductive.
Elagin's theorem \cite[Theorem~6.2]{El} now gives the asserted
decomposition.

Both components are stable under tensoring with representations.
Thus projection onto \(\cA^G\) induces an \(R(G)\)-linear
idempotent \(P_{\cA}\) on \(K_0^G(X)\). Its image is a direct
summand of a finite free module, so its rank is locally constant,
hence constant over the domain \(R(G)\).

Evaluation at the identity is the dimension homomorphism.
By the strip bases of \sectionref{sec:kapranov}, forgetting the
action induces an isomorphism
\[
 K_0^G(X)\otimes_{R(G),\dim}\Z \xrightarrow{\ \sim\ } K_0(X).
\]
Forgetting the action takes a projection triangle to the ordinary
projection triangle by uniqueness. Thus \(P_{\cA}\) specializes
to the projection onto \(K_0(\cA)\). It suffices here that the
ambient strip bundles are linearized.
\end{proof}

\begin{lemma}[Spectral labels of a subcategory]\label{lem:labels}
Each admissible \(\cA\subseteq\cD\) has a set \(L(\cA)\subseteq\cI\)
with
\[
 |L(\cA)|=\operatorname{rank}K_0(\cA),\qquad
 L(\cA(1))=L(\cA)+1,\qquad
 L(\ang{E_I^t})=L(\ang{A_I^t})=\{I\}.
\]
Inclusions give inclusions, semiorthogonality gives disjointness,
and a full semiorthogonal decomposition gives a partition.
\end{lemma}
\begin{proof}
Now evaluate at \(g=(1,\zeta,\ldots,\zeta^{N-1})\).
The elementary symmetric functions take integer values and
the determinant is \(\pm1\), so evaluation maps \(R(G)\) to
\(\Z\). Inversion permutes the eigenvalues, hence a representation
and its dual have the same value. Thus the equivariant Euler form
\[
 \chi_G(E,F)=\sum_i(-1)^i[\operatorname{Ext}^i_X(E,F)]
\]
becomes bilinear on \(K_0^G(X)\otimes_{R(G),g}\Z\).

In any strip this form is the dot product. Indeed, the complete
symmetric functions \(\mathsf h_i\) at \(g\) have generating series
\(1/(1-x^N)\). For shapes \(\alpha,\beta\), \eqref{eq:samestrip}
and Jacobi--Trudi give
\begin{equation}\label{eq:dot}
 \chi_G(E_I^t,E_J^t)(g)
   =\det(\mathsf h_{\beta_i-i-\alpha_j+j})_{i,j=1}^k=\delta_{IJ}.
\end{equation}
All indices are at most \(N-1\), with \(\mathsf h_i=0\) for \(i<0\).
Only index zero contributes, and the two lists
\((\beta_i-i)_i,(\alpha_j-j)_j\) are strictly decreasing.

The splitting into the image and kernel of \(P_{\cA}\) survives
evaluation. Semiorthogonality gives vanishing of the Euler form
from the image to the kernel. By the symmetry of \eqref{eq:dot}
the two summands are therefore orthogonal. Write a standard
basis vector as \(e_I=u+v\) in this splitting. Then
\[
 1=\|u\|^2+\|v\|^2 .
\]
The squared norms are nonnegative integers, so exactly one
summand contains \(e_I\). Thus the image is spanned by the basis
vectors it contains. Let \(L(\cA)\) index these vectors.
Their number is \(\operatorname{rank}K_0(\cA)\)
by Lemma~\ref{lem:descent}.

The coordinate lines are independent of the strip. For a label
\(I\) in opposite strips, the two classes pair to \(\pm1\) by
\eqref{eq:diagonal}. Both are unit vectors for the same positive
definite form \eqref{eq:dot}, so by the equality case of the
Cauchy--Schwarz inequality they agree up to sign. At a cut compare
both choices with a common opposite strip. Between cuts the bundles
are constant. Thus \(E_I^t(1)=E_{I+1}^{t+1}\) translates the lines
and twisting the decomposition translates \(L(\cA)\).

In \eqref{eq:proj} the equivariant mutation expresses \([U_I^t]\)
in the higher coordinates. Both \([A_I^t]\) and \([E_I^t]\) are
orthogonal to those coordinates, so their specialized classes agree.
Each generates the coordinate line of \(I\), which accounts for the
whole rank of its exceptional subcategory.

Finally, the image of \(P_{\cA}\) is the image of \(K_0(\cA^G)\)
under inclusion, so nested subcategories give nested images.
Semiorthogonal subcategories give orthogonal images by \eqref{eq:dot},
and additivity of ranks gives coverage for a full decomposition.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:ranks}]
The sets \(L(\cA_j)\) are nested and the translates
\(L(\cA_j)+j\) partition \(\cI\). As in Proposition~\ref{prop:marks},
each point of \(L(\cA_0)\) starts a consecutive string.
If the strings on \(O\) have lengths \(d_1,\ldots,d_s\), their
contribution to the first \(n\) ranks is
\[
 \sum_{i=1}^s\min(n,d_i)\ \ge\ \min\Bigl(n,\sum_{i=1}^s d_i\Bigr)
 =\min(n,|O|).
\]
Summing gives \eqref{eq:ranks}. Equality at \(n=1\) forces one
string per orbit and thus equality for every \(n\).
Proposition~\ref{prop:marks} realizes this by marking once on
each orbit over zero, since every other orbit already gives
one entry of support \(N\).

For a rectangular block the \(N\) translates of its label set
are disjoint. Hence it contains at most one label per free orbit
and none on short orbits. Theorem~\ref{thm:enlarge} attains the bound.
It also gives a full rectangle if every orbit is free, while
a short orbit forces the total rectangular rank below \(\binom Nk\).
Each stabilizer has order dividing both \(k\) and \(N\), and
for a common prime divisor \(p\) a union of \(k/p\) cosets of
the subgroup of order \(p\) gives a short orbit.
\end{proof}

\begin{corollary}[Minimality up to phantoms]\label{cor:phantom}
Let \(\cA_0\) be the first block of a Lefschetz decomposition with
\(\operatorname{rank}K_0(\cA_0)=|\mathfrak O|\). If
\(\cA'_0\subseteq\cA_0\) is the first block of another Lefschetz
decomposition, then
\(\cA_0=\ang{\cA_0\cap\cA_0'{}^{\perp},\cA'_0}\) and
\(K_0(\cA_0\cap\cA_0'{}^{\perp})=0\).
\end{corollary}
\begin{proof}
Since \(\cA'_0\) is admissible, each \(F\in\cA_0\) sits in a
triangle \(F'\to F\to F''\) with \(F'\in\cA'_0\) and
\(F''\in\cA_0'{}^{\perp}\). As \(F'\in\cA_0\), also \(F''\in\cA_0\).
This gives the decomposition. By additivity of \(K_0\) and
Theorem~\ref{thm:ranks} with \(n=1\), the first component has
\(K_0\) of rank zero. It is a direct summand of the free group
\(K_0(X)\), hence zero.
\end{proof}

\section{Two orders and the Stokes basis}\label{sec:orders}

The generators of the repeated block were projected at their
individual entrances. To read the block in a Stokes basis we
must see it at one phase. We first sort the entrances by height at a
fixed direction, then identify the resulting projections with
the asymptotic columns. This gives the selection rule of
Corollary~\ref{cor:stokesblocks}. In
\sectionref{sec:cv} and \sectionref{sec:exterior} we construct
the same projections starting from projective space.

\subsection{From entrances to heights}\label{sec:sort}

Throughout this section we use the unshifted convention
\eqref{eq:proj}. An entrance compares a value with the origin
by \(h_I(t)=0\). An exchange in height order compares two values
by \(h_I(t)=h_J(t)\).

Fix a direction \(a\). A label of positive height entered before
\(a\), so we must compare its entrance object with a projection
at a \emph{later} time. Corollary~\ref{cor:contact} compares a
source with targets at \emph{earlier} times. To reverse the
direction, we pass to the opposite strip and use the dual
collection. This will identify the object at its own height
modulo higher levels, precisely the information needed to sort
the positive entries by mutation.

\begin{lemma}[Leading object in a later direction]\label{lem:leading}
Suppose \(T<u<T+H\) and put \(c=h_I(u)\). Then
\[
 A_I^T\in\cC_u(\ge c),\qquad
 A_I^T\simeq A_I^u\otimes\Delta^{-b}[-b\ell]
       \quad\text{in }\cC_u(\ge c)/\cC_u(>c).
\]
Here \(b=b(I;T,u)\) counts upward changes of lift as in
Corollary~\ref{cor:contact}.
\end{lemma}
\begin{proof}
Take \(v=u-H\) and \(F=A_I^T\). By Theorem~\ref{thm:support},
\(M_F(v)=-c\). Thus \(F\) kills \(\cC_v(>-c)\), which gives
\(F\in\cC_u(\ge c)\) by \eqref{eq:antiweak}.

We compute the coefficients \(\RHom(F,D_J^u)^\vee\) in the
second filtration of \eqref{eq:filtrations}. Below height \(c\)
they vanish by the strict form of \eqref{eq:dualfil}. At height
\(c\), put \(b'=b(J;v,u)\). Since \(\RHom(F,-)\) kills all levels
above \(-c\) at \(v\), we can apply \eqref{eq:duallevel} and then
\eqref{eq:contact} to get
\[
 \RHom(F,D_J^u)\simeq\RHom(F,E_J^v)\otimes\Delta^{b'}[b'\ell]
                  \simeq\delta_{IJ}\Delta^b[b\ell].
\]
For \(J=I\) the changes of lift from \(v\) to \(u\) split at \(T\),
so \(b'=b(I;v,T)+b\). Dualizing gives the claimed coefficient of
\(E_I^u\), which represents \(A_I^u\) in the quotient. All other
terms have strictly higher height. The filtration is equivariant,
so the determinant character also holds in equivariant \(K\)-theory.
\end{proof}

For an entrance we can now compare the two orders by testing maps
in opposite directions. Let \(a\) be generic and \((s,I)\) an entrance
with \(0<|s-a|<H\), and put \(b=b(I;\min(s,a),\max(s,a))\).
Then
\begin{equation}\label{eq:twoorders}
 \begin{aligned}
 s<a,\quad h_J(a)\le h_I(a)&\quad\Longrightarrow\quad
 \RHom(A_J^a,B_{s,I})\simeq\delta_{IJ}\Delta^{-b}[-b\ell],\\
 a<s,\quad h_J(a)\ge h_I(a)&\quad\Longrightarrow\quad
 \RHom(B_{s,I},A_J^a)\simeq\delta_{IJ}\Delta^{-b}[-b\ell].
 \end{aligned}
\end{equation}
The second line is \eqref{eq:contact}. For the first, apply
\(\RHom(A_J^a,-)\) to the comparison in Lemma~\ref{lem:leading}.
It kills the higher levels. At equal heights genericity gives
\(S_J=S_I\), so \eqref{eq:equalvalues} gives the indicated line
for \(J=I\) and zero otherwise.

\begin{proposition}\label{prop:sort}
For generic \(a\) consider the full collection in \eqref{eq:middle},
written as
\begin{equation}\label{eq:bothorders}
 \ang{(B_{s,I})_{a-H<s<a},\ (A_I^a)_{I\in\cZ},\
                             (B_{s,I})_{a<s<a+H}} .
\end{equation}
It becomes \((A_I^a)_I\) in decreasing order of \(h_I(a)\), up to
shifts and constant lines, by the following mutations. In the first
list move higher entries to the left, right-mutating the displaced
entries. In the last list move lower entries to the right,
left-mutating the displaced entries. Use only strict inversions.
\end{proposition}

\begin{proof}
Attach to each entrance the height \(c=h_I(a)\) of its label.
We claim that both tests in \eqref{eq:twoorders} remain valid
for the objects carrying these labels after every exchange.

\smallskip
\noindent\emph{Positive heights.}
At a strict inversion \((E,F)\) with \(E\) of height \(c\)
and \(F\) higher, replace the pair by \((F,\RR_F E)\).
For \(h_J(a)\le c\), the first test gives \(\RHom(A_J^a,F)=0\).
Thus right mutation preserves all the tested maps into \(E\).

After sorting, identify the entries from the highest level down.
The strict vanishings put the entry labeled \(I\) in
\(\cC_a(\ge c)\), since the \(A_J^a\) of lower height generate
the rest of the full collection. By induction the preceding,
strictly higher entries generate \(\cC_a(>c)\). Semiorthogonality
puts our entry in their left orthogonal, hence in level \(c\)
by \eqref{eq:layers}. This level is completely orthogonal by
genericity and \eqref{eq:equalvalues}. The first test now
identifies the entry as \(A_I^a\) up to a line and shift.

\smallskip
\noindent\emph{Negative heights.}
At an inversion \((E,F)\) with \(F\) of height \(c\) and \(E\)
lower, use \((\LL_E F,E)\). For \(h_J(a)\ge c\) the second test
gives \(\RHom(E,A_J^a)=0\), so left mutation preserves the tested
maps out of \(F\).

Now work from the lowest level up. Vanishing of maps to higher
levels puts the sorted entry in the span of the \(A_J^a\) of
height at most \(c\). By induction all lower levels occur to its
right, so it lies in their right orthogonal. Again this leaves
exactly level \(c\), where the second test identifies \(A_I^a\)
up to a line and shift. The middle list in \eqref{eq:bothorders}
is unchanged.
\end{proof}

Thus one collection gives the rectangular order by the single
Serre rotation in Proposition~\ref{prop:rectangle}, and the order
by projected critical values by Proposition~\ref{prop:sort}.

\subsection{The asymptotic basis at one phase}\label{sec:gamma}
Work over \(\C\) at Novikov parameter one. We use the framing
\(\Phi_Y\) of Galkin, Golyshev and Iritani
\cite[\S\S3.4, 4.5]{GGI}.
It takes a cohomology class to a flat section of the quantum
connection on the universal cover of \(\C^\times\). Put
\[
 \gamma_Y(E)=\widehat\Gamma_Y\operatorname{Ch}(E),\qquad
 \widehat\Gamma_Y=\prod_{\delta}\Gamma(1+\delta),\qquad
 \operatorname{Ch}(E)=\sum_p(2\pi\ii)^p\operatorname{ch}_p(E),
\]
where \(\delta\) runs through the Chern roots of \(TY\).
Write \(\Psi_J\) for the primitive idempotent at the point \(J\)
of \eqref{eq:factor}, rescaled to have Poincar\'e square one.
This leaves a choice of sign for each \(J\).

We take \(\omega=2\pi/N\) and use the real lifts
\begin{equation}\label{eq:phase}
 \alpha=\frac{\pi(k-1)}{N},\qquad
 \phi_t=\alpha-\frac{\pi}{2}-\omega t,\qquad
 \beta_t=\phi_t+\frac{\pi}{2}.
\end{equation}
For \(I^\dagger=\{k-1-j:j\in I\}\) modulo \(N\), we have
\begin{equation}\label{eq:mark}
 u_I:=\kappa(I^\dagger)=Ne^{\ii\alpha}\overline{S_I}
     =\overline{\kappa(I)},\qquad
 e^{-\ii\phi_t}u_I=N\bigl(h'_I(t)/\omega+\ii h_I(t)\bigr).
\end{equation}
Thus for generic \(a\), \(\phi_a\) is admissible in the sense of
\cite[\S2.5]{GGI}. Distinct eigenvalues have distinct imaginary
parts after rotation by \(-\phi_a\).

\begin{theorem}[Height projections and Gamma II]\label{thm:gamma}
For generic \(a\), the asymptotic basis of \(X\) at phase \(\phi_a\)
consists, up to signs, of the classes \(\gamma_X(A_I^a)\).
More precisely, for some \(\eta>0\), as \(z\to0\) in
\(|\arg z-\phi_a|<\pi/2+\eta\),
\begin{equation}\label{eq:asymptotic}
 \Phi_X\bigl(\gamma_X(A_I^a)\bigr)(z)
   =e^{-u_I/z}\bigl(\pm\Psi_{I^\dagger}+O(z)\bigr).
\end{equation}
In decreasing height order, with the signs of the unshifted
projections, the upper triangular Stokes matrix of \cite{GGI}
is \(\bigl(\chi(A_I^a,A_J^a)\bigr)_{I,J}\).
\end{theorem}

\begin{proof}
We first compute the leading term of a strip bundle \(E_I^t\)
on the ray \(\arg z=\beta_t\). Then we let \(t\) run through a
half-turn. Lemma~\ref{lem:leading} will give the leading term of
the \emph{fixed} projection \(A_I^a\) throughout the turn.

\smallskip
\noindent\emph{Projective rays.}
Put \(P=\mathbb P(V^\vee)\) and \(b_j=\gamma_P(\cO(j))\).
By \cite[\S5.3]{GGI}, \(\Phi_P(b_j)\) is the radial solution
at \(N\zeta^{-j}\) with lifted direction \(\theta_j=-\omega j\).
After rotating this vertex to \(N\), the chord directions are
\(\arg(\zeta^r-1)=\pi/2+\pi r/N\bmod 2\pi\) for \(1\le r<N\).
Thus the Laplace path can turn from the outward ray by any
angle of absolute value \(<\pi/2+\pi/N\).
The Laplace integral adds \(\pi/2\) at each end
\cite[Remark~2.5.8]{GGI}, giving the sector
\[
 |\arg z-\theta_j|<\pi+\pi/N .
\]
For every \(j\) in the strip at \(t\) this sector contains the
ray \(\arg z=-\omega t\), even at a cut, since \(\omega|j-t|\le\pi\).

\smallskip
\noindent\emph{Rotation and Satake.}
We need two rotations. The first accounts for the twist
\(\cO_P(j)\). The second puts all the projective solutions at
the divisor parameter required by quantum Satake.
Write \(\Phi_Y(z)\) for the framing evaluated at \(z\). With
\(\rho_Y\) cup product by \(c_1(Y)\) and \(\mu_Y\) acting by
\(p-\dim(Y)/2\) in degree \(2p\), its normalization at infinity is
\cite[Proposition~2.3.1]{GGI}
\[
 \Phi_Y(z)=(2\pi)^{-\dim(Y)/2}z^{-\mu_Y}T_Y(z)z^{\rho_Y},
 \qquad T_Y(\infty)=1 .
\]
Along the divisor parameter \(s c_1(P)\) the two flat equations
\cite[(2.2.3)]{GGI} give \((\partial_s+z\partial_z+\mu_P)y=0\).
Thus the transported framing is
\[
 Y_s(z)=e^{-s\mu_P}\Phi_P(e^{-s}z)
   =(2\pi)^{-(N-1)/2}z^{-\mu_P}T_P(e^{-s}z)z^{\rho_P}e^{-s\rho_P}.
\]
At \(s=-\ii\omega j\) the quantum product returns to its initial
value since \(e^{Ns}=1\). Uniqueness at infinity therefore gives
\(T_P(e^{\ii\omega j}z)=T_P(z)\). Put \(x=c_1(\cO_P(1))\).
Since \(c_1(P)=Nx\), the final factor acts on \(b_0\) by
multiplication by \(e^{2\pi\ii jx}\). Thus
\[
 \Phi_P(z)b_j=Y_{-\ii\omega j}(z)b_0
   =e^{\ii\omega j\mu_P}\Phi_P(e^{\ii\omega j}z)b_0 .
\]
This accounts for the minus sign in \(\theta_j\).

The Satake map sends
\(x^{\lambda_1+k-1}\wedge\cdots\wedge x^{\lambda_k}\)
to the Schubert class \(\sigma_\lambda\) for each diagram in
the rectangle. Quantum Satake uses the divisor
\(\ii\alpha c_1(P)=(k-1)\pi\ii x\). Now take \(s=\ii\alpha\).
On the ray \(\arg z=\beta_t\) the argument of \(e^{-\ii\alpha}z\)
is \(-\omega t\). In \(Y_{\ii\alpha}(z)b_j\) the exponential
is therefore
\[
 \exp\bigl(-N\zeta^{-j}/(e^{-\ii\alpha}z)\bigr)
   =\exp(-N y_j/z),\qquad y_j=e^{\ii\alpha}\zeta^{-j}.
\]
For \(D=\binom k2\) we have
\begin{equation}\label{eq:satake}
 \ii^{-D}\operatorname{Sat}\circ\bigwedge^k Y_{\ii\alpha}(z)
 =\Phi_X(z)\circ (2\pi\ii)^{-D}e^{-\ii\alpha\rho_X}
             \operatorname{Sat}.
\end{equation}
Indeed, Satake intertwines the rotated connection on the wedge,
the grading and the classical action of \(c_1\)
\cite[Proposition~6.2.5 and Lemma~6.2.7]{GGI}. By the same
uniqueness at infinity it carries \(\bigwedge^k T_P(e^{-\ii\alpha}z)\)
to \(T_X(z)\). Restoring the last factor \(e^{-\ii\alpha\rho_P}\)
and using \(k\dim P-\dim X=2D\) gives \eqref{eq:satake},
the normalization of \cite[Proposition~6.5.1]{GGI}.

Take \(I^t=\{q_1>\cdots>q_k\}\) in the strip with bottom \(m\).
For \(m=0\), \cite[Proposition~6.6.1]{GGI} identifies the input
to \(\Phi_X(z)\) on the right of \eqref{eq:satake}. For general
\(m\) write \(q_i=m+\alpha_i+k-i\) as in \eqref{eq:bundle}.
The common translation factors \(e^{2\pi\ii m c_1(\cO_X(1))}\)
out of the Satake determinant \cite[Lemma~6.6.2]{GGI}. This is
precisely the Chern character \(\operatorname{Ch}(\cO_X(m))\), so
\[
 (2\pi\ii)^{-D}e^{-\ii\alpha\rho_X}
 \operatorname{Sat}(b_{q_1}\wedge\cdots\wedge b_{q_k})
 =\gamma_X(E_I^t).
\]

\smallskip
\noindent\emph{The mark at a repeated eigenvalue.}
On the left of \eqref{eq:satake} the exponentials multiply to
\(e^{-u_I/z}\), since \(N\sum_{j\in I}y_j=u_I\).
The leading projective vectors remain orthonormal under
\(e^{-\ii\alpha\mu_P}\), since \(\mu_P\) is skew for the
Poincar\'e pairing. Satake changes
the pairing on their wedge by \((-1)^D\) \cite[Lemma~6.2.8]{GGI},
so the factor \(\ii^{-D}\) restores square one.

When several labels give \(u_I\), we need more than the
\(c_1\)-eigenvalue. By \cite[Remark~6.2.6]{GGI}, multiplication
by the \(r\)-th power sum acts on the wedge by summing the
actions of \(x^r\) on the individual factors. At the shifted
divisor the eigenvalue of \(x\) on the \(j\)-th projective
vector is \(y_j\). Thus the power sums have eigenvalues
\[
 p_r=\sum_{j\in I}y_j^r,\qquad 1\le r\le k .
\]
For instance, the triples \(014,025\) on \(\Gr(3,6)\) from
\sectionref{sec:why} both give \(p_1=\zeta\), but their values
of \(p_2\) are \(1+\zeta\) and \(-1-\zeta\), respectively.
In general Newton's identities recover all \(k\) coefficients
below the leading term of \(\prod_{j\in I}(u-y_j)\) from
\(p_1,\ldots,p_k\). Since the Novikov variable has codimension
\(N>k\), none of these identities receives a quantum correction.
Thus we know the entire degree \(k\) factor in \eqref{eq:factor}. Since
\(y_j=e^{-\ii\alpha}\zeta^{k-1-j}\), its label is \(I^\dagger\).
The joint eigenspace is a line, so the unit vector is
\(\pm\Psi_{I^\dagger}\). This proves \eqref{eq:asymptotic}
for \(E_I^t\) in place of \(A_I^a\) near the ray \(\beta_t\).

\smallskip
\noindent\emph{From a ray to a sector.}
Take \(\varepsilon>0\) small enough that \(A_I^T=A_I^a\)
for \(|T-a|<\varepsilon\). For each
\(a-\varepsilon<t<a+H+\varepsilon\) choose such a \(T\) with
\(T<t<T+H\). Lemma~\ref{lem:leading} gives
\[
 [A_I^a]\ \in\ (-1)^{b(I;T,t)\ell}[E_I^t]
      +\Span_{\Z}\{[E_J^t]:h_J(t)>h_I(t)\}.
\]
On \(z=r e^{\ii\beta_t}\) the modulus of \(e^{-u_J/z}\) is
\(e^{-Nh_J(t)/r}\). The higher terms are exponentially smaller,
also on a neighborhood of this ray with the strip held fixed.
The leading sign agrees on overlaps by uniqueness of the limit
after multiplication by \(e^{u_I/z}\). Since \(\omega H=\pi\),
these neighborhoods cover the sector in \eqref{eq:asymptotic}
for \(0<\eta<\omega\varepsilon\), including its boundary.

This proves the identification by \cite[Proposition~2.5.1]{GGI}.
The Stokes entries pair the first section at \(e^{-\pi\ii}z\)
with the second at \(z\) \cite[Proposition~2.6.4]{GGI}. In the
Gamma framing this is the Euler pairing in the stated order
\cite[Lemma~3.4.6]{GGI}.
\end{proof}

\subsection{The entrance phases and the two blocks}\label{sec:phases}
For an entrance \((s,I)\), \eqref{eq:mark} gives
\(e^{-\ii\phi_s}u_I=Nh'_I(s)/\omega>0\).
The class of \(B_{s,I}\) gives, up to sign in the Gamma framing,
the column at the lateral phase \(\phi_s+0\), meaning
\(\phi_{s-\varepsilon}\) for sufficiently small \(\varepsilon>0\).
Indeed, use the strip on the left at \(s\). The only additional
higher targets at \(s-\varepsilon\) have height zero at \(s\)
and smaller derivative than \(I\). Theorem~\ref{thm:support}
kills maps from \(A_I^s\) to them. The triangle \eqref{eq:proj}
therefore still gives the right projection at \(s-\varepsilon\).
At a cut \eqref{eq:cut} accounts for the change to the strip
on the right. Proposition~\ref{prop:sort} assembles these
individual choices into the collection of Theorem~\ref{thm:gamma}.

In the fixed cohomology space of \cite[\S4.5]{GGI}, let
\(F_0(\phi)\) span the asymptotic columns with \(u=0\).
Write \(F_{>0}(\phi)\) and \(F_{<0}(\phi)\) for the spans with
\(\im(e^{-\ii\phi}u)\) positive and negative respectively.
For \(\cA\subseteq\cD\) write \(K(\cA)\) for the image of
\(K_0(\cA)_{\C}\) in \(K_0(X)_{\C}\).

\begin{corollary}[The two blocks and the polarization]\label{cor:stokesblocks}
Fix generic \(a\). For every generic \(t\in[a,a+1]\) we have
\begin{equation}\label{eq:onelist}
 \cB_a=\ang{A_I^t:h_I(a)<0<h_I(a+1)} .
\end{equation}
At \(t=a\) this selects precisely the columns in the open
sector \(-\omega<\arg(e^{-\ii\phi_a}u_I)<0\).
In the Gamma framing,
\begin{equation}\label{eq:stokesblocks}
 \begin{aligned}
 \gamma_X K(\cR_a)&=F_0(\phi_a),\\
 \gamma_X K(\cB_a)&=F_{>0}(\phi_a-\omega)\cap F_{>0}(\phi_a-\pi).
 \end{aligned}
\end{equation}
Take column coordinates in the basis of Theorem~\ref{thm:gamma}
at \(a\), with Stokes matrix \(S\). Let \(U\) be the unique
unipotent \(N\)-th root of \((-1)^d(S^{\mathsf T})^{-1}S\). Then
\begin{equation}\label{eq:stokespolar}
 \gamma_X K(\cB_a)=U F_{>0}(\phi_a)\cap F_{<0}(\phi_a),
 \qquad [\tau_*]=U_{\cZ,\cZ}.
\end{equation}
Here the submatrix uses the rows and columns over zero.
\end{corollary}
\begin{proof}
For \(t\le u\le t+H\) we have
\[
 \cP_u=\ang{A_I^t:h_I(u)>0}.
\]
At \(u=t\) this is \eqref{eq:layers}. At \(u=t+H\) the negative
entries at \(t\) generate \(\cP_{t+H}\) by \eqref{eq:layers}
and \eqref{eq:middle}. In the interior, descend through the
positive heights at \(u\). Modulo the strictly higher levels
Lemma~\ref{lem:leading} identifies each \(A_I^t\) with its
counterpart at \(u\) up to line and shift, giving the equality
by induction.

Apply this to \(u=a+1,a+H\). By \eqref{eq:filtrations} the two
subcollections intersect in the span of their common entries,
giving \eqref{eq:onelist} by \eqref{eq:intersection}.
The sector description follows from \eqref{eq:mark} and
\(\phi_{a+1}=\phi_a-\omega\). The two sets of classes are
subsets of a single basis, so intersection
also commutes with passage to \(K\). Now Theorem~\ref{thm:gamma}
gives \eqref{eq:stokesblocks} since
\(\gamma_X K(\cP_u)=F_{>0}(\phi_u)\) for generic \(u\).

Let \(U\) represent Pl\"ucker twist. In the Gamma framing it is
cup multiplication by \(e^{2\pi\ii c_1(\cO_X(1))}\), hence
unipotent. Serre duality gives
\[
 S^{-1}S^{\mathsf T}=(-1)^d U^{-N}
\]
since the Serre functor is twist by \(-N\) followed by shift by
\(d\). The finite logarithm on unipotent matrices gives uniqueness
of the root. Twisting carries \(\cP_a\) to \(\cP_{a+1}\), and
the negative entries at \(a\) generate \(\cP_{a+H}\). This proves the
intersection in \eqref{eq:stokespolar}.

For \(Z\in\cR_a\), the triangle \(B\to Z(1)\to\tau Z\)
has \(B\in\cB_a\). Thus \(\gamma_X(B)\) lies in the negative span.
Taking the zero coordinates of \(U\gamma_X(Z)\) gives \(\gamma_X(\tau Z)\).
This proves the submatrix formula.
\end{proof}

For the unshifted columns the last matrix sends \(I\) to \(I+1\)
with sign \((-1)^{\ell c_I}\) by \eqref{eq:shift}.
The integral shifts in Proposition~\ref{prop:polar} carry more
information than these signs.

There is also a description by growth. On the ray \(\beta_a\)
the sections tending to zero correspond to \(F_{>0}(\phi_a)\).
On the opposite ray \(\beta_a-\pi\) the signs of the heights
reverse. Thus boundedness on both rays picks out the residual
space, while decay on \(\beta_{a+1}\) and \(\beta_a-\pi\) picks
out the repeated block. Indeed both boundary rays of the half-turn
lie inside the sector of \eqref{eq:asymptotic}, and the leading
idempotents are independent even for coincident exponents.

Formula \eqref{eq:onelist} selects generators of one block.
Its twists need not occur together in one Stokes basis.

\begin{example}[Why mutation is necessary]\label{ex:regroup}
On \(\Gr(2,5)\) take generic \(3/4<t<1\). In the strip
\([-1,3]\) the singleton heights \(\cos(\omega(j-t))\) decrease in the order
\(1,0,2,-1,3\). Denote pairs of lifts by juxtaposition.
By \eqref{eq:samestrip} the entries \(01,12,13\) are unchanged
by projection, and the only higher bundle receiving maps from
\(E_{02}^t=\cU^\vee\) is \(E_{12}^t=\cO(1)\). Hence
\[
 A_{01}^t=\cO,\qquad A_{13}^t=\cU^\vee(1),\qquad
 [A_{02}^t]=[\cU^\vee]-5[\cO(1)]
\]
in ordinary \(K\)-theory. The absolute ranks include \(1,2,3\).
A full rectangle of five twists of two objects has at most two
absolute ranks, even allowing shifts. No reordering suffices.

Even the positive entries \(01,13\), one per orbit, fail as a
block since \(\Hom(\cO(1),\cU^\vee(1))=V\). The entrances in
\((t-1,t)\) are \(12,13\) at \(1/4,3/4\) respectively
(\sectionref{sec:planes}). They give the block
\(\ang{\cO(1),\cU^\vee(1)}\).
\end{example}

\subsection{Changing the direction}\label{sec:chamber}
Sorting changes the order at a fixed direction. We can also
vary the direction itself.

\begin{proposition}[Change of chamber]\label{prop:wall}
For generic \(a\) the pair \((\cR_a,\cB_a)\) is constant between
consecutive entrance times. Take generic \(a_-<s<a_+\)
close enough that \(s\) is the only entrance time between them.
Let \(\cE\) be generated by all entrances at \(s\), and \(\mathcal F\) by
the entrances in \((s,s+1)\). Then
\begin{equation}\label{eq:wall}
 \cB_{a_-}=\ang{\cE,\mathcal F},\qquad
 \cB_{a_+}=\ang{\mathcal F,\cE(1)},\qquad
 \cR_{a_+}=\RR_{\cE}\cR_{a_-}.
\end{equation}
\end{proposition}
\begin{proof}
The entrance times are periodic modulo one. Between entrances
the ordered list in the unit interval is unchanged, and its
\(N\) twists determine the residual right orthogonal.
Individual choices of shifts need not be locally constant.
The first two identities follow by moving the ends of the interval
together. In \eqref{eq:rect} at \(a_-\), mutate the initial pair
\((\cR_{a_-},\cE)\) to \((\cE,\RR_{\cE}\cR_{a_-})\).
Rotate \(\cE\) to the end by the inverse Serre functor. It becomes
\(\cE(N)\), completing the last block of the new rectangle.
Its residual right orthogonal is therefore as claimed. This argument
moves simultaneous entrances together.
\end{proof}

\subsection{The exterior-power classes}\label{sec:cv}
We now compute the columns of Theorem~\ref{thm:gamma} by exterior
powers. The calculation has two parts. Formula \eqref{eq:cvwedge}
computes the projected classes in the strip basis. To compare
with Cotti and Varchenko \cite[\S\S8.3, 9.5]{CV}, we then account
for the order of the factors, the choice of linearizations and
a common Pl\"ucker twist.

\smallskip
\noindent\emph{Projective space and its exterior powers.}
Work over the representation ring of \(\GL(V)\).
For \(P=\mathbb P(V^\vee)\) put \(e_j=[\cO_P(j)]\).
In a strip at \(t\) set
\begin{equation}\label{eq:cvrows}
 r_j=\#\{d\in\Z:0<d<2(t-j)\},\qquad
 f_j=\sum_{d=0}^{r_j}(-1)^d[\Lambda^d V^\vee]e_{j+d}.
\end{equation}
The \(r_j\) larger lifts of strictly greater singleton height
are precisely \(j+1,\ldots,j+r_j\).
Writing \(\mathcal T_P\) for the tangent bundle of \(P\),
the projection of \(\cO_P(j)\) is
\((\Lambda^{r_j}\mathcal T_P)(j)[-r_j]\), of class \(f_j\).
Indeed the exterior Euler sequence represents it by a complex
starting with \(\cO_P(j)\) in degree zero and having terms
\(\Lambda^d V^\vee\otimes\cO_P(j+d)\) in degrees \(1\le d\le r_j\).
It has no maps to the crossed terms by Bott vanishing for
\(\Omega_P^{r_j}(d)\) in this range, nor to smaller lifts by
exceptionality.

Identify \(e_{q_1}\wedge\cdots\wedge e_{q_k}\) for
\(q_1>\dots>q_k\) in the strip with \([E_I^t]\).
Then, even at a wall,
\begin{equation}\label{eq:cvwedge}
 [A_I^t]=f_{q_1}\wedge\cdots\wedge f_{q_k}.
\end{equation}
Indeed \eqref{eq:samestrip} and skew Jacobi--Trudi identify the
Euler form with the determinant of the projective Euler pairings,
dualizing coefficients in the first variable. If \(h_J(t)>h_I(t)\),
every matching of lifts from \(I^t\) to \(J^t\) increases at least
one singleton height. Thus each determinant term pairing this
wedge with \([E_J^t]\) vanishes. Moreover every correction in
\eqref{eq:cvrows} raises height. This characterizes the class in
\eqref{eq:proj}, since the higher bundles in Kapranov order have
unitriangular Euler matrix.

\smallskip
\noindent\emph{Order of the projective factors.}
For generic \(a\) put \(M=\floor{a+N/2}\), \(m=M-N+1\),
\(x=a+N/2-M\). Order \(m,\ldots,M\) by increasing distance to
\(a\), equivalently by decreasing singleton height. With \(b\)
the nearest integer to \(a\), the pairs \((j,r_j)\) at \(t=a\)
start as follows, stopping after \(N\) terms.
\[
\begin{array}{c|ccccc}
 a<b &(b,0)&(b-1,1)&(b+1,0)&(b-2,3)&\cdots\\
 a>b &(b,0)&(b+1,0)&(b-1,2)&(b+2,0)&\cdots
\end{array}
\]
For odd \(N\) the first row occurs when \(x<1/2\), since \(x\)
is the fractional part of \(a+1/2\). For even \(N\) it occurs
when \(x>1/2\), since \(x\) is then the fractional part of \(a\).
Comparing with the four lists preceding (9.30) of \cite{CV},
we find that in either parity the projective classes \(f_j\)
in this order give
\[
 Q'_{-M}\quad(0<x<1/2),\qquad Q''_{-M}\quad(1/2<x<1).
\]
Genericity excludes the boundary cases by Remark~\ref{rem:half}.

\smallskip
\noindent\emph{Characters and twist.}
Use \(V^\vee\) as the defining representation in \cite{CV}.
In their polynomial notation \(X=[\cO_P(-1)]\). Their
\(X^{-j}(-j-r_j)\) is precisely \(f_j\) in \eqref{eq:cvrows},
with \(e_{j+d}=X^{-j-d}\). The number in parentheses is the
last exponent retained. To pass to the lists with tildes, reduce
the initial exponent \(-j\) modulo \(N\). The polynomial rule
after (9.32) of \cite{CV} multiplies \(f_j\) by
\[
 d_j=\bigl((-1)^{N+1}\det V^\vee\bigr)^{\lceil j/N\rceil},
 \qquad 0\le -j+N\lceil j/N\rceil<N.
\]
Let \(J(I)\) be the positions of \(I^a\) in the list, and
\(\epsilon_I\) the sign reordering these lifts to decreasing
integer order. With \(\bullet\) the chosen prime or double prime,
the basis of \cite[Corollary~8.6 and Theorem~9.23]{CV} satisfies
in torus-equivariant \(K\)-theory
\begin{equation}\label{eq:cvbasis}
 [\,{}^{(k)}\!\mathcal Q^\bullet_{-M,J(I)}\,]
 =\epsilon_I\Bigl(\prod_{j\in I^a}d_j\Bigr)[A_I^a(k-1)] .
\end{equation}
Indeed (8.3)--(8.4) of \cite{CV} send the decreasing wedge of
the \(e_j\) to the strip bundle twisted by
\(\det(\Lambda^2\cU^\vee)=\cO(k-1)\). For arbitrary \(m\)
factor the common power out of each row of the alternant.
Now apply \eqref{eq:cvwedge}.

For example, take \(N=5\) and \(a=1/8\). Then \(M=2\) and
\(x=5/8\), so the list is \(Q''_{-2}\), with pairs
\[
 (0,0),\ (1,0),\ (-1,2),\ (2,0),\ (-2,4).
\]
On \(\Gr(2,5)\) take positions \(2,3\). The lifts \(1,-1\)
are already decreasing. The last term of \(f_{-1}\) drops out
because it contains \(e_1\), giving
\[
 f_1\wedge f_{-1}
  =e_1\wedge e_{-1}-[V^\vee]e_1\wedge e_0
  =[\cU]-[V^\vee\otimes\cO]=-[\cQ].
\]
Only \(j=1\) contributes a character, so \eqref{eq:cvbasis}
gives \(-[\det V^\vee\otimes\cQ(1)]\).

\subsection{A lift by exterior mutations}\label{sec:exterior}
The exterior braid on exceptional bases is described in
\cite[\S7.4, Proposition~7.14]{CDG} and
\cite[Proposition~8.7]{CV}. We follow a particular braid in
\(\cD\). When two adjacent lifts exchange places, every choice
of the other \(k-1\) lifts gives a pair to mutate. The members
of such a pair need not be adjacent in the Grassmannian list.
We will show that we can bring them together by exchanging
completely orthogonal objects.

\begin{proposition}\label{prop:braid}
Take \(t=a\) in \eqref{eq:cvrows}. Start with the list
\(m,\ldots,M\) and the strip bundles in
lexicographic order of their increasing tuples of positions.
Write \(F_I\) for the current object of label \(I\).
For \(p=m,\ldots,b-1\), in turn, move \(p\) right past
\(p+1,\ldots,p+r_p\). At each adjacent exchange of \(p,q\),
for every \((k-1)\)-set \(K\) disjoint from them perform
\begin{equation}\label{eq:exterior}
 (F_{Kp},F_{Kq})\longmapsto
 (F_{Kq},\RR_{F_{Kq}}F_{Kp}),\qquad Kp=K\cup\{p\}.
\end{equation}
Keep labels on the objects and leave the other objects unchanged,
including those with both indices. One can bring the pairs together
and restore lexicographic order by completely orthogonal exchanges.
The final object of label \(I\) is \(A_I^a\).
\end{proposition}

To justify these exchanges we vary the singleton heights while
keeping their order fixed. Two incomparable tuples can then be
made to have the same total height. The half-turn argument will
force orthogonality at such a tie.

On \(D=[m,M]\cap\Z\) take distinct real \(w_j\), increasing up
to a peak \(b\) and decreasing thereafter, and extend periodically.
Here \(b\) may be any index, including an endpoint. Put
\[
 w_I=\sum_{j\in I}w_j,\qquad
 A_I(w)=\RR_{\ang{E_J^D:w_J>w_I}}E_I^D,
\]
using the strip as superscript. From the peak to the minimum
there are two chains on the cycle. Write \(R,L\) for their
internal vertices, going by increasing and decreasing indices
respectively. Order the singletons by decreasing weight.
In the example \(N=5\), \(a=1/8\) above, the two passes give
\[
 (-2,-1,0,1,2)\longmapsto(-1,0,1,2,-2)
              \longmapsto(0,1,-1,2,-2).
\]
At the end \(R=\{1,2\}\) and \(L=\{-1\}\).

\begin{lemma}\label{lem:weights}
Suppose no two members of \(L\) are consecutive in this order.
Then \(A_I(w)\) depends only on the singleton order. Distinct
labels of equal weight, and labels incomparable componentwise
in their tuples of positions, give completely orthogonal objects.
\end{lemma}
\begin{proof}
Suppose \(I\ne J\), \(w_I=w_J\) and
\(\RHom(A_I(w),A_J(w))\ne0\). To distinguish the two equal sums,
count only the excess of each summand over a threshold \(x\).
The difference is
\[
 G(x)=\sum_{i\in I}(w_i-x)_+-\sum_{j\in J}(w_j-x)_+,
 \qquad y_+=\max(y,0).
\]
We will show that \(G\) is nonnegative on the weights of \(R\)
and positive somewhere there. Duality will give the opposite
inequality on \(L\). The isolation of the left vertices will
then rule out a negative value by a bound on the slopes of \(G\).

\smallskip
\noindent\emph{The right chain.}
For \(B=[b-N+1,b]\) or \([b-N,b-1]\), the calculation
\eqref{eq:match} for maps from \(E_I^D\) to \(E_K^B\) gives
\(q\le r\le b\) or \(b\le r+N\le q\) on matched rows.
Thus nonzero maps require \(w_K>w_I\) or \(K=I\).
On the diagonal concentration and unimodularity give a shifted
line as in Theorem~\ref{thm:bott}. For \(F=A_I(w)\), call
\(K\) active if \(\RHom(F,E_K)\ne0\) in the current strip.
By the projection triangle the largest active weight in \(D\)
is \(w_I\). In \(B\) the smallest is \(w_I\), attained only by \(I\).

To go from \(D\) to \(B=[b-N+1,b]\) we must move
\(M,M-1,\ldots,b+1\) down by \(N\), in this order. We want
each moving index to be the unique minimum at the time it moves,
so that the completion argument applies. For arbitrary \(c_r>0\)
put
\[
 v_j(\lambda)=\lambda w_j+g(w_j),\qquad
 g(x)=\sum_{r\in R}c_r(x-w_r)_+ .
\]
The minimum of the \(v_j(\lambda)\) is the intercept of the
line of slope \(-\lambda\) supporting the graph of \(g\) from
below on the weight interval. As \(\lambda\) decreases from
\(+\infty\) to \(-\infty\), the point of contact moves from
left to right. Each vertex is the unique point of contact for
an open interval of slopes. The interior vertices occur exactly
at the weights of \(R\), since \(c_r\) is the slope jump at \(w_r\).

In the five-lift example take \(c_1=c_2=1\) and assign weights
\(5,4,3,2,1\) to the final list \(0,1,-1,2,-2\), respectively.
\[
\begin{tikzpicture}[x=1.70cm,y=.67cm,>=stealth,line cap=round,
                    line join=round,font=\footnotesize]
 \draw[->,black!50] (0,0)--(5.55,0) node[right,black] {\(x\)};
 \draw[->,black!50] (0,-.65)--(0,4.45) node[above,black] {\(y\)};
 \foreach \y in {1,2,4}
   \draw[black!50] (0,\y)--(-.05,\y) node[left,black] {\(\y\)};
 \foreach \x/\y/\j in {1/0/-2,2/0/2,3/1/-1,4/2/1,5/4/0}{
   \draw[black!30,densely dotted] (\x,-.82)--(\x,\y);
   \node[below,ink] at (\x,-.83) {\(w_{\j}=\x\)};
 }
 \draw[sea,very thick] (1,0)--(2,0)--(4,2)--(5,4);
 \draw[clay,dashed,thick] (.78,-.61)--(5.42,1.71)
      node[right,clay] {\(y=(x-2)/2\)};
 \foreach \x/\y in {1/0,2/0,4/2,5/4}
   \fill[sea] (\x,\y) circle (2pt);
 \draw[ink,thick,fill=white] (3,1) circle (2.1pt);
 \node[sea] at (2.25,3.1) {\(g(x)=(x-2)_++(x-4)_+\)};
\end{tikzpicture}
\]
The dashed line has slope \(1/2\) and touches only at \(w_2\).
The point at \(w_{-1}\) lies inside a segment and is never the
unique point of contact.

In general the minimizer visits the minimum of \(w\), then
\(R\) in increasing weight, then \(b\). The indices to move
are exactly this list with \(b\) omitted and the minimum
omitted if it is \(m\). Move each during its interval of strict
minimum.

At each move the spans above any threshold of
\(v_K=\sum_{j\in K}v_j\) agree by Lemma~\ref{lem:completion}
in both directions. In fact the old and new bundles for \(K\)
generate the same span modulo strictly higher levels, since
every other completion replaces the minimum by a larger value.
At the maximum \(\RHom(F,-)\) kills the higher levels, so
the maximizing active labels are preserved through each move.
As in Lemma~\ref{lem:maximum}, \(\max_{K\ \mathrm{active}}v_K\)
is locally a maximum of fixed affine functions, hence convex.
At \(+\infty\) its slope is the largest active weight in \(D\).
At \(-\infty\) it is the smallest active weight in \(B\).
Both are \(w_I\), so the maximum is affine and equals \(v_I\)
by uniqueness at the negative end.

Since \(w_J=w_I\), the cone of \(A_J(w)\to E_J^D\) receives
no maps from \(F\). Our nonzero map therefore makes \(J\)
active in \(D\), giving \(v_J\le v_I\) for large \(\lambda\).
The two functions have the same slope.
Equality would keep \(J\) active at the maximum through every
move, contradicting uniqueness in \(B\). Hence
\[
 0<v_I-v_J
  =\sum_{i\in I}g(w_i)-\sum_{j\in J}g(w_j)
  =\sum_{r\in R}c_r G(w_r).
\]
Since the positive \(c_r\) are arbitrary, \(G(w_r)\ge0\) for
every \(r\in R\), with strict inequality for at least one \(r\).
This argument used no isolation hypothesis.

\smallskip
\noindent\emph{The left chain.}
To obtain inequalities on \(L\) we pass to the dual
Grassmannian. Complementing a subset and reversing all weights
preserves comparisons of total weights. We first check that it
also preserves the nonvanishing of our morphism complex.

Apply the endpoint calculation to \(T=[b+1,b+N]\) with weights
\(-w\). The peak is \(M\) or \(M+1\), and \(D\) is one of its
two backward strips. Thus the first filtration of
\eqref{eq:filtrations} expresses \(E_I^D\) in terms of \(D_J^T\)
with \(w_J>w_I\) and one shifted line times \(D_I^T\).
Descending induction as in \eqref{eq:dualfil} identifies the
higher spans and then the projections up to lines and shifts.
By \eqref{eq:dualbundle} these are the projections on \(X'\)
for complementary lifts in \(T-k\), giving \(j-k\) weight
\(-w_j\). Their totals are \(w_I-\sum_{j\in D}w_j\), so the
order and the nonzero map are preserved.

Reversing the weights exchanges the peak and the minimum, so
the new right vertices correspond to \(L\). For the function
\(\widetilde G\) of the two complements, cancellation gives
\[
 \widetilde G(-x)
 =\sum_{j\in J}(x-w_j)_+-\sum_{i\in I}(x-w_i)_+
 =-G(x).
\]
Indeed \((x-w)_+-(w-x)_+=x-w\), and the linear terms cancel
since \(|I|=|J|\) and \(w_I=w_J\). The right chain argument
on \(X'\) now gives \(G(w_l)<0\) for some \(l\in L\).

At the two endpoint weights \(G\) vanishes. At every right
vertex it is nonnegative. By isolation, both neighbors of
\(w_l\) in weight order therefore have nonnegative values.
The slopes of \(G\) between consecutive weights are integers.
The slope just to the left of \(w_l\) is at most \(-1\), and
that just to the right is at least \(1\). A jump of at least
two is impossible, since
\[
 G'(w_l+)-G'(w_l-)=\mathbf1_{l\in I}-\mathbf1_{l\in J}.
\]
This proves orthogonality at ties.

\smallskip
\noindent\emph{Constancy.}
Under a small perturbation the only new higher targets were
tied with \(I\). For any such \(J\) the projection triangle gives
\(\RHom(A_I(w),E_J^D)\simeq\RHom(A_I(w),A_J(w))=0\).
Thus the old projection triangle still works. This gives
constancy on the connected cone of each singleton order.

Write \(j_1,\ldots,j_N\) for this order and let \(n_I(r)\)
count the entries of \(I\) in the first \(r\) positions. Then
\[
 w_I-w_J=\sum_{r=1}^{N-1}
    \bigl(n_I(r)-n_J(r)\bigr)(w_{j_r}-w_{j_{r+1}}).
\]
For incomparable tuples the differences of counts have both
signs. We can therefore choose positive successive gaps making
the sum zero. Orthogonality at this tie proves the assertion
for the whole cone.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:braid}]
For increasing integer order the projections are the original
bundles by \eqref{eq:samestrip}. The end indices
\(p+r_p=\floor{2a}-p\) decrease by one. Thus at each step
\(p,\ldots,p+r_p\) is still an initial segment, and the final
order is by increasing distance to \(a\). Once \(p\) starts
moving the peak is \(p+1\). Indices to the right occur in
increasing order and those to the left in decreasing order.
Successive previously moved indices are separated by a right
index, and \(p+r_p+1\) separates \(p\) from \(p-1\) if \(p>m\).
Thus Lemma~\ref{lem:weights} applies throughout. Lexicographic
and total weight order both extend componentwise order. Any two
linear extensions differ by adjacent swaps of incomparable
entries, hence by completely orthogonal exchanges here.

At a singleton exchange set \(w_p=w_q\) and take the other
weights generic. The only ties are then the stated pairs at separate
levels. Use total weight order close to the wall. Project the
two entries at each tie through the common higher span.
The resulting \(P,Q\) form an exceptional pair in that order
by the sorting argument of \eqref{eq:layers}, since \(p<q\).
On the old side \(Q\) already has no maps to \(P\), so both
projections persist. On the new side \(P\) must project further
through \(Q\), giving \eqref{eq:exterior}. All other entries keep
their higher spans. Induction gives the projections for the final
order, which by the lemma we may compute with the cosine weights.
\end{proof}

In particular the unshifted \(A_I^a\) are constant between
consecutive points of \(\tfrac12\Z\). To lift \eqref{eq:cvbasis} one can
apply its twist, characters and shifts for the signs at the end.
This identifies a specified lift without asserting uniqueness
of exceptional objects of a given class.

\section{Examples and residual orbits}\label{sec:examples}

We first ask when one Schur bundle per orbit suffices and compare
the resulting blocks with Fonarev's. We then count the orbits over zero.
Figure~\ref{fig:roots} illustrates the three kinds of orbit.

For odd \(N\) the directions \(T=1/8,5/8\) used in
\sectionref{sec:planes} and \sectionref{sec:gr35} are generic.
Otherwise a nonzero difference
\(z\) of spectral sums, allowing zero, would give
\(e^{4\pi\ii T/N}=-z/\bar z\in\mathbb Q(\zeta)\).
Its \(N\)th power is \(\ii\), impossible since adjoining \(\ii\)
doubles the cyclotomic degree.

\subsection{Two-planes and a quadric}\label{sec:planes}
For \(k=2\) the entrance objects have a simple form. A pair with
nonzero sum has integer lifts \(q,q+b\) with \(0<b<N/2\). An
entrance occurs at \(s=q+b/2-N/4\). Both lifts lie to the right
of \(s\) in its strip, where cosine decreases. By \eqref{eq:samestrip}
a target receiving a nonzero map has both lifts at least as large,
so cannot have higher height. Thus
\(B_{s,I}=\Sym^{b-1}\cU^\vee(q)\).

For odd \(N\ge5\) these entrances recover the lists of Eager, Hori,
Knapp and Romo. Let \(\vartheta\) be the theta angle of the
\(N\)-R\o dland model in \cite[\S7]{EHKR}, in the conventions used
there. Then
\[
 a=\frac12-\frac{3N}{4}-\frac{\vartheta}{2\pi},\qquad
 a<s<a+N\quad\Longleftrightarrow\quad
 \left|q+\frac{b-1}{2}+\frac{\vartheta}{2\pi}\right|<\frac N2 .
\]
For \(0\le b-1\le(N-3)/2\) this is the straight-path bound on
the \(U(2)\) weights in \cite[(7.189)--(7.190)]{EHKR}. For generic
\(a\) the first unit gives \(\cB_a\), the rest its twists.

For the R\o dland model \(N=7\), each window has three rows of
seven consecutive twists. Write \(q_r\) for the starting exponent
in the row of \(\Sym^r\cU^\vee\). The four
lists of \cite[\S3.10]{EHKR} occur in Donovan's construction
\cite[Proposition~2.2]{Don}, with \(m_r=q_r+r+6\).
Window \(\mathbf C\) gives Kuznetsov's collection
\cite[Theorem~4.1]{KuzLines}. The last row below records the
three starting bundles by pairs of lifts, adding one common
twist for \(\mathbf B,\mathbf D\) to display all pairs in
\(\{0,1,2,3\}\).
\[
\begin{array}{c|cccc}
 &\mathbf A&\mathbf B&\mathbf C&\mathbf D\\ \hline
 (q_0,q_1,q_2)&(1,0,0)&(1,0,-1)&(0,0,0)&(0,0,-1)\\
 \text{pairs}&12,02,03&23,13,03&01,02,03&12,13,03
\end{array}
\]
All six pairs occur unchanged in both Stokes bases of
\sectionref{sec:cv} at \(-1/2<t<1/2\), \(t\) generic, after
removing the factors and twist of \eqref{eq:cvbasis}. Indeed
the singleton heights decrease on \(0,1,2,3\), so
\eqref{eq:samestrip} excludes maps to higher targets.
Neither basis gives a whole window by reordering. For example
\eqref{eq:cvwedge} gives in ordinary \(K\)-theory
\[
 f_1\wedge f_{-1}=e_1\wedge(e_{-1}-7e_0)
     =[\cU]-7[\cO]=-[\cQ],
\]
of absolute rank five. For \(t>0\) the extra term \(21e_1\) of
\(f_{-1}\) drops out of the wedge. Every window entry has rank
at most three.

The entrance condition selects
\(q_r=\floor{a+5/4-r/2}+1\). Thus \(q_0-q_2=1\), and the
two possibilities up to common twist are exactly
\(\mathbf A,\mathbf D\). Keeping \(t=1/8\) fixed in
\eqref{eq:onelist}, the choices \(a=-7/8,-3/8\) select the
starting triples of \(\mathbf A,\mathbf D(1)\), respectively.
The individual \(\SU(2)\) representations
are the same in all four lists. The difference lies in the
choice of determinant lifts.

Put \(m=\floor{(N-1)/2}\). Fonarev's repeated block uses \(q=0\)
for \(1\le b\le m\) \cite[\S3.1, Theorem~4.1]{Fon}. Its entrances
span \((m-1)/2\), so they fit in an open unit interval exactly
for \(N\le6\). A common twist preserves this span. Moreover a
rectangular block cannot contain both \(E\) and \(E(j)\) for a
nonzero bundle \(E\) and \(j>0\), since \(\Hom(E(1),E(j))\ne0\).
Each spectral block contains one twist of each symmetric power.
Thus \(N=7\) is the first case in which no spectral block is a twist
of Fonarev's repeated block.

On \(\Gr(2,7)\) Fonarev's generators \(\cO,\cU^\vee,\Sym^2\cU^\vee\)
enter at \(-5/4,-3/4,-1/4\). At \(T=a+1=1/8\) all three are
positive. So is \(\cO(1)\), whose inverse twist receives the
identity of \(\cO\). Grade restriction excludes \(\cO\) and gives
\[
 \cB_a=\ang{\cU^\vee,\Sym^2\cU^\vee,\cO(1)}.
\]
Both lists have supports \((7,7,7)\). Even as abstract categories
the blocks differ. By \eqref{eq:samestrip} their Euler matrices
\(\chi\) have entries \((x,y,z)=(7,28,7)\) and \((7,7,0)\)
in positions \(12,13,23\). The basis invariant
\(\operatorname{tr}(\chi^{-1}\chi^{\mathsf T})=3-x^2-y^2-z^2+xyz\)
is \(493\) and \(-95\), respectively.

On \(\Gr(2,4)\), take \(0<a<1/2\) generic. The strip is
\(\{-1,0,1,2\}\) and \(\cP_a=\ang{\cO(-1),\cO}\). The zero
labels \(\{0,2\}\) and \(\{1,3\}\) give the bundles
\(\cU^\vee\) and \(\cU^\vee(-1)\simeq\cU\).
The first is already left orthogonal to \(\cP_a\). For the
second, the nontrivial projection is the tautological sequence
\[
 \cQ[-1]\longrightarrow\cU\longrightarrow V^\vee\otimes\cO .
\]
Here \(\RHom(\cU,\cO)=V\) and the coevaluation is the tautological
inclusion. The two sources \(\cU\) and \(\cO\) are left orthogonal
to \(\cO(-1)\).
The only entrance in \((a,a+1)\) is \(\{1,2\}\) at \(1/2\),
with projection \(\cO(1)\). Thus, up to shifts, the decomposition is
\[
 \ang{\cU^\vee,\cQ,\cO(1),\cO(2),\cO(3),\cO(4)} .
\]
For the two zero labels the floors in \eqref{eq:norm} are \(0,-1\),
respectively. The polarization exchanges the normalized generators \(\cU^\vee,\cQ\),
the two spinor bundles, with a shift of one in each direction. For the standard collections
see \cite[Examples~1.6--1.7]{KSold}.
Neither spinor can be adjoined, since its label returns after
two twists under the polarization.

\subsection{A block of width two on \texorpdfstring{\(\Gr(3,5)\)}{Gr(3,5)}}\label{sec:gr35}
Recall the universal sequence
\(0\to\cQ^\vee\to V\otimes\cO\to\cU^\vee\to0\).
\begin{lemma}\label{lem:gr35}
On \(\Gr(3,5)\) the block \(\cB_{T-1}\) is \(\ang{\cO,\cU^\vee}\)
at \(T=1/8\) and \(\ang{\cU,\cO}\) at \(T=5/8\).
These exhaust the possibilities up to twist. At \(5/8\) the bundle
\(\cU^\vee\) is positive but fails grade restriction in degree two.
\end{lemma}
\begin{proof}
Translation gives two cycles
\[
 (012,\ 123,\ 234,\ 034,\ 014),\qquad
 (013,\ 124,\ 023,\ 134,\ 024).
\]
Neither lies over zero. Thus \(\cR_a=0\) and the block has width
\(\binom53/5=2\). Fonarev's representatives are \(012,013\),
giving \(\cO,\cU^\vee\).

The sums for \(013,012\) have arguments \(\pi/5,2\pi/5\),
respectively, so their entrances are at \(-3/4,-1/4\).
Translating these times by integers gives the positive labels
at \(T=1/8\) in order of entrance, \(034,024,014,013,012\).
The last two enter in \((T-1,T)\). The label \(013\) gives \(\cU(-1)\)
(Figure~\ref{fig:lifts}). By \eqref{eq:samestrip} the only strictly
higher bundle receiving maps from it is \(\cO(-1)\).
The coevaluation and its cokernel are
\[
 \cU(-1)\longrightarrow V^\vee\otimes\cO(-1)
                 \longrightarrow \cQ(-1)\simeq\Delta^{-1}\cQ^\vee .
\]
The label \(012\) gives \(\cO\) and needs no mutation.
The values of \(\rho_3\) are \(1/2,3/2\), so up to constant lines
the normalized pair is \(\cQ^\vee[-1],\cO[-1]\). No Schur bundle of
\(\cU^\vee\) has rank two. Yet the universal sequence gives
\(\ang{\cQ^\vee,\cO}=\ang{\cO,\cU^\vee}\), precisely Fonarev's block.
This is the one-box case of Doyle's comparison of the two
Grassmannian presentations of the block \cite[Lemma~4.4]{Doyle}.

Although its row \(3\) lies outside the strip \([-2,2]\), the bundle
\(\cU^\vee\) belongs to \(\cP_{1/8}\). Splicing the preceding sequence,
tensored by \(\Delta\), with the universal sequence gives the
Buchsbaum--Rim complex~\cite{BR}
\begin{equation}\label{eq:br}
 0\longrightarrow\Delta \cU(-1)\longrightarrow
 \Delta V^\vee\otimes\cO(-1)\xrightarrow{\psi}
 V\otimes\cO\longrightarrow \cU^\vee\longrightarrow0 .
\end{equation}
Here \(\psi\) is the skew matrix of complementary maximal minors.
The three terms before \(\cU^\vee\), in degrees \(-2,-1,0\), present it
using the positive labels \(013,014,012\). Thus \eqref{eq:br}
puts \(\cU^\vee\) in \(\cP_{1/8}\), making \(\cU^\vee(-1)\) a target.
Of the five individual bundles in this positive strip only \(\cO\)
passes. Indeed \(\cO(-2),\cO(-1),\cU^\vee(-1)\) are themselves targets,
and the coevaluation above excludes \(\cU(-1)\).

As \(T\) crosses \(1/4\), \(034\) leaves the positive half-plane
and \(124\) enters, replacing \(013\) in the last unit.
The lift of \(013\) changes later, at \(T=1/2\).
At \(T=5/8\) the entrances \(012,124\) give
\(\ang{\cO,\cQ^\vee(1)}=\ang{\cU,\cO}\) by the dual universal sequence.
Thus \(\cO,\cU\) pass. To test \(\cU^\vee\), observe that the three
bundles \(\cO,\cU^\vee,\cU\) have labels \(012,013,124\) in \([-1,3]\).
In particular \(\cU(-1)\) is now a target.
The other four targets are \(\cO(-j),\cU^\vee(-j)\) for \(j=1,2\).
They receive no derived maps from \(\cU^\vee\) by semiorthogonality of
the first rectangle. Since also \(\RHom_X(\cU^\vee,\cO)=0\), the connecting
maps
\[
 \Hom_X(\cU^\vee,\cU^\vee)\ \simeq\ \operatorname{Ext}^1_X(\cU^\vee,\cQ^\vee)\
 \simeq\ \operatorname{Ext}^2_X(\cU^\vee,\Delta \cU(-1))
\]
carry the identity to the class of \eqref{eq:br}. The same sequence
that presented \(\cU^\vee\) at \(1/8\) obstructs it at \(5/8\).
Ordinary maps to the probe bundles miss the obstruction. These two
blocks exhaust the possibilities up to twist, since the entrance
times modulo one are \(1/4,3/4\).
\end{proof}
\begin{remark}[Fiber degree]\label{rem:fiber}
Let \(\pi:Y^\times=\cO_X(-1)^\times\to X\) be the punctured
Pl\"ucker cone. Since \(\pi\) is affine with
\(\pi_*\cO_{Y^\times}=\bigoplus_{n\in\Z}\cO_X(n)\), the grading by
fiber degree gives
\(\RHom_{Y^\times}(\pi^*E,\pi^*F)_n\simeq\RHom_X(E,F(n))\).
Thus grade restriction at \(T\) asks for the vanishing of the part
of fiber degree \(-1\) of all morphisms to pullbacks of \(\cP_T\).
On \(\Gr(3,5)\), forgetting the fiber degree trivializes
\(\pi^*\cO(1)\). Then \eqref{eq:br} shows that the pullbacks of
\(\ang{\cO,\cU^\vee}\) and \(\ang{\cU,\cO}\) generate the same
subcategory, and \([\pi^*\cU^\vee]=[\pi^*\cU]\) in \(K_0(Y^\times)\).
With the grading retained, the extension class of \eqref{eq:br}
has fiber degree \(-1\) and cohomological degree two, which is
the obstruction to \(\cU^\vee\) at \(T=5/8\) in Lemma~\ref{lem:gr35}.
\end{remark}

\subsection{A block not generated by Schur bundles}\label{sec:schur}
On \(\Gr(3,5)\) the mutation in \sectionref{sec:gr35} changes
the basis of a block generated by Schur bundles of \(\cU^\vee\).
The next example shows that the change of basis need not be possible.

\begin{lemma}\label{lem:gr38}
On \(\Gr(3,8)\), in every generic direction, the Schur bundles of
\(\cU^\vee\) in the spectral block, including all determinant
twists, span a subcategory of rank five or six on \(K_0\).
In particular they cannot generate the block of rank seven.
\end{lemma}
\begin{proof}
Three eighth roots cannot form an equilateral triangle, so
\(w=\binom83/8=7\). Write \(Q\) for the three integers specifying
a bundle \(E(Q)\). By Lemma~\ref{lem:completion} it belongs to
\(\cP_t\) exactly when every completion of \(Q\) in the strip
at \(t\) has positive height.

By \eqref{eq:intersection} we test at \(T=a+1\) and \(T+3\).
Translation reduces to \(0<T<1\), and reflection
\((T,Q)\mapsto(1-T,4-Q)\) exchanges the tests. Thus take \(0<T<1/2\).
In the strips \([-3,4]\) at \(T\) and \([0,7]\) at \(T+3\),
read the rows in order of increasing integer. In each case their
heights, divided by \(\cos(\pi T/4)\), are
\begin{equation}\label{eq:schurrows}
 (-u,-x,v,1,u,x,-v,-1),\qquad
 x=\tan(\pi T/4),\quad u=\frac{1+x}{\sqrt2},\quad v=\frac{1-x}{\sqrt2}.
\end{equation}
Here \(1>u>v>x>0\) and \(v+x<u\). Each strip must contain
at least two rows of \(Q\), since even the largest height cannot
offset \(-1,-u\) in a completion. If it contains exactly two,
their heights must sum to more than one, so both must be positive.
Indeed the worst completion adds \(-1\), and a pair already
containing \(-1\) fails even with the next smallest height.

If one row lay outside the union, the other two would each have
to be positive in both strips. Only row \(2\) is.
Nor can \(Q\) extend past both ends
of \([0,4]\). Its common row would be \(2\), and adding a row
below zero gives at most \(x+v<1\) in the first strip.

If one row is below zero, the other two must be positive in
the second strip, hence form \(23,24\) or \(34\). In the first
strip the extra row contributes \(v\) at \(-1\) and at most \(-x\)
otherwise, so only \((-1,2,3)\) survives. A row above four leaves
\(01,02\) or \(12\) in the first strip. The extra row contributes
\(x\) at \(5\) and at most \(-v\) otherwise in the second strip.
Since \(x+v<u\), only \(125\)
survives, and it passes the first test exactly when \(u+x>1\).

Of the ten triples in \([0,4]\), the first test excludes
\(034,134,234\) and requires \(u+x>1\) for \(124\). The second
excludes \(012,014\) and requires \(u+x<1\) for \(013\).
The complete list is therefore
\[
 \{(-1,2,3),023,024,123\}\ \cup\
 \begin{cases}
 \{013\}&u+x<1,\\
 \{124,125\}&u+x>1 .
 \end{cases}
\]
Equality is excluded by genericity. All these triples lie in one
strip \([-1,6]\), hence form an exceptional subcollection.
\end{proof}

\subsection{Counting the zero fiber}\label{sec:zero-count}
Extend \(S_I\) to subsets of every size. Put \(\zeta_m=e^{2\pi\ii/m}\),
\(F_N(x)=\sum_{I\subseteq\Z/N\Z,\ S_I=0}x^{|I|}\) and
\(z_{k,N}=[x^k]F_N(x)\). By Sivek's theorem on distinct roots
\cite[Theorem~2]{Sivek}, the residual category in \eqref{eq:main}
is nonzero precisely when both \(k\) and \(N-k\) are nonnegative
integer combinations of prime divisors of \(N\). For coprime \(k,N\)
this also detects a strict width gap, since every orbit is free.

\begin{proposition}\label{prop:poly}
If \(m=\operatorname{rad}(N)\) is the product of the distinct
prime divisors of \(N\), then \(F_N=F_m^{N/m}\). For distinct
primes \(p,q\),
\[
 F_p(x)=1+x^p,\qquad
 F_{pq}(x)=(1+x^q)^p+(1+x^p)^q-1-x^{pq}.
\]
\end{proposition}
\begin{proof}
Put \(e=N/m\). The extension
\(\mathbb Q(\zeta)/\mathbb Q(\zeta^e)\) has degree \(e\).
The powers \(1,\zeta,\ldots,\zeta^{e-1}\) are a basis, so the
selected roots in each residue class modulo \(e\) must sum to zero
separately. This proves the first assertion. For \(p\) prime use
the minimal polynomial of a primitive \(p\)-th root.

Arrange the \(pq\)-th roots in a \(p\times q\) array by multiplying
\(p\)-th roots by \(q\)-th roots. By Lam and Leung
\cite[Theorem~3.3]{LL}, every vanishing sum of these roots is a
nonnegative integral combination of full rows and columns.
For a subset the summands must be disjoint. Since every row meets
every column, we may choose rows or columns, with only the empty
and full sets counted twice.
\end{proof}

\begin{proposition}[First free orbit over zero]\label{prop:firstfree}
There is a vanishing subset with trivial stabilizer precisely
when \(N\) has at least two distinct prime divisors and the two
smallest \(p<q\) satisfy \(N>pq\). In this case the least size
is \(p+q\), with exactly \(N/(pq)-1\) free orbits of this size.
\end{proposition}
\begin{proof}
For a prime power all vanishing subsets are unions of cosets of
the subgroup of prime order. For \(N=pq\) each is a union of rows
or of columns. In both cases all nonempty vanishing subsets
have nontrivial stabilizer.

Suppose now \(N>pq\). Decompose a vanishing subset of size at
most \(p+q\) into disjoint minimal vanishing subsets. Each is a
regular polygon of prime order, allowing an antipodal pair.
Indeed, by Lam and Leung \cite[Theorem~4.8]{LL}, any other minimal
sum requires a third prime divisor of \(N\). Writing \(r\) for
the third smallest, the number of terms is then at least
\[
 p(q-1)+r-q\ \ge\ p(q-1)+2
   =p+q+(p-1)(q-2)>p+q,
\]
since \(q\) and \(r\) are odd.

Polygons of a single size have a common nontrivial rotation.
Thus a free subset in this range must consist of a \(p\)-gon
and a \(q\)-gon. They lie in different cosets of \(\mu_{pq}\),
since within one coset they intersect. Conversely, in different
cosets the two polygons are recovered from their union by their
unequal sizes. A rotation preserving both has order dividing
both \(p\) and \(q\), hence is trivial. Each of the \(N/p\)
choices of the \(p\)-gon excludes the \(p\) possible \(q\)-gons
in its coset. Dividing \((N/p)(N/q-p)\) by \(N\) gives the count.
\end{proof}

\smallskip
\noindent\textbf{Polarization cycles.}
For \(r\mid N\), write \(f(r)\) for the number of labels of
\(\cZ\) fixed by translation by \(r\). Then
\[
 f(N)=z_{k,N},\qquad f(r)=\binom{r}{kr/N}\quad(r<N),
\]
with value zero for a nonintegral lower index. Indeed a union of
length-\(N/r\) cycles for \(r<N\) automatically has sum zero.
By M\"obius inversion, as in \cite[Lemma~3.9]{KSold}, the
number of orbits of length \(p\) in \(\cZ\) is
\(p^{-1}\sum_{r\mid p}\mu(p/r)f(r)\).
Proposition~\ref{prop:polar} supplies the shift on each such orbit.

\subsection{Five-planes and the width gap}
At \(N=12\), Proposition~\ref{prop:poly} gives
\(F_{12}(x)=((1+x^2)^3+2x^3)^2\). The coefficient of \(x^5\)
is \(12\). Its labels are translates of
\(\{0,4,8\}\cup\{1,7\}\), a triangle and a disjoint antipodal pair.
Their common height is identically zero. The residual category is
\(\Perf(\bk)^{\oplus12}\), and \(\tau\) acts by a single cycle
with total shift \(35\).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.08,line cap=round,line join=round]
 \begin{scope}[xshift=-4.55cm]
 \draw[black!40] (0,0) circle (1.34);
 \foreach \a in {0,...,4}
   \fill[black!45] ({72*\a}:1.34) circle (1.22pt);
 \draw[ink,semithick] (0:1.34)--(72:1.34)--(216:1.34)--cycle;
 \foreach \a in {0,1,3}{
  \fill[ink] ({72*\a}:1.34) circle (2.23pt);
  \node[font=\footnotesize] at ({72*\a}:1.62) {\(\a\)};
 }
 \draw[black!50] (-.065,0) -- (.065,0) (0,-.065) -- (0,.065);
 \fill[clay] (36:{1.34*(2*cos(36)-1)}) circle (1.8pt);
 \node[clay,font=\small] at (.31,.48) {\(S_I\)};
 \node[font=\small] at (0,-2) {\(\Gr(3,5)\)};
 \end{scope}
 \begin{scope}
 \draw[black!40] (0,0) circle (1.34);
 \foreach \a in {1,3}
   \fill[black!45] ({90*\a}:1.34) circle (1.22pt);
 \draw[sea,semithick,dashed] (0:1.34)--(180:1.34);
 \foreach \a in {0,2}{
  \fill[sea] ({90*\a}:1.34) circle (2.23pt);
  \node[font=\footnotesize] at ({90*\a}:1.62) {\(\a\)};
 }
 \fill[clay] (0,0) circle (1.65pt);
 \node[clay,font=\small] at (0,-.32) {\(S_I=0\)};
 \node[font=\small] at (0,-2) {\(\Gr(2,4)\)};
 \end{scope}
 \begin{scope}[xshift=4.55cm]
 \draw[black!40] (0,0) circle (1.34);
 \foreach \a in {0,...,11}{
  \fill[black!45] ({30*\a}:1.34) circle (1.22pt);
 }
 \draw[ink,semithick] (0:1.34)--(120:1.34)--(240:1.34)--cycle;
 \draw[sea,semithick,dashed] (30:1.34)--(210:1.34);
 \foreach \a in {0,4,8}{
  \fill[ink] ({30*\a}:1.34) circle (2.23pt);
  \node[font=\footnotesize] at ({30*\a}:1.62) {\(\a\)};
 }
 \foreach \a in {1,7}{
  \fill[sea] ({30*\a}:1.34) circle (2.23pt);
  \node[font=\footnotesize] at ({30*\a}:1.62) {\(\a\)};
 }
 \fill[clay] (0,0) circle (1.65pt);
 \node[clay,font=\small] at (.08,-.32) {\(S_I=0\)};
 \node[font=\small] at (0,-2) {\(\Gr(5,12)\)};
 \end{scope}
\end{tikzpicture}
\caption{Three translation orbits. The label \(013\) on the left
has nonzero sum and period five. The two zero sums have periods
two and twelve. On the right the triangle and the diameter
each sum to zero.}\label{fig:roots}
\end{figure}

\begin{corollary}\label{cor:five}
For \(N>5\) the number of residual generators on \(\Gr(5,N)\) is
\begin{equation}\label{eq:family}
 z_{5,N}=\mathbf1_{5\mid N}\frac{N}{5}+
          \mathbf1_{6\mid N}\frac{N(N-6)}{6},
\end{equation}
where \(\mathbf1_{r\mid N}\) indicates divisibility by \(r\).
The first term gives one orbit of length \(N/5\) when present.
The second gives \(N/6-1\) free orbits when \(6\mid N\).
The respective orbit shifts are \(N-5\) and \(5(N-5)\).
\end{corollary}
\begin{proof}
A short orbit of five-element sets has stabilizer of order
five, hence consists of the \(N/5\) regular pentagons when
\(5\mid N\). By Proposition~\ref{prop:firstfree}, a free orbit over zero
requires \(p+q\le5\), so \(p=2\), \(q=3\) and \(6\mid N\).
There are \(N/6-1\) such orbits when \(6\mid N\), including none at \(N=6\).
Proposition~\ref{prop:polar} gives the shifts.
\end{proof}

In particular if \(6\mid N\) and \(5\nmid N\), the difference
between the full rectangular width and the spectral width is
\(N/6-1\). This difference is unbounded even among coprime pairs.

\appendix
\section{Hemisphere periods and the moving line}\label{sec:physics}

This appendix explains where the rotating line comes from. Nothing
in Sections~\ref{sec:input}--\ref{sec:examples} depends on it.
Work over \(\C\) and consider the two-dimensional \(\SU(k)\) gauge
theory with \(2\le k<N\), \(N\) fundamentals and vanishing
tree-level superpotential. In its hemisphere partition function the
trace constraint introduces a Fourier variable, and the
displacement of its contour plays the role of the direction \(t\).

\subsection{The period of a Wilson line}
A Wilson line, specified by a representation of the gauge group,
enters the hemisphere partition function through its character.
We use the localization formula of Hori and Romo
\cite[(5.75), (6.1)]{HR} in the form for a single representation
given in \cite[(2.42)--(2.44)]{EHKR}, with Neumann boundary
conditions on the matter fields. Take complex twisted masses
\(z_1,\ldots,z_N\) with \(\re z_j>0\). Choose a dominant integral
\(U(k)\) lift \(\lambda\) of the weight and put
\(q_a=\lambda_a+k-a\),
\(\Gamma_z(s)=\prod_{j=1}^N\Gamma(z_j+s)\) and
\(\Delta_0(\sigma)=\prod_{a<b}(\sigma_a-\sigma_b)\).
Up to overall constants, the real-contour expression is
\begin{equation}\label{eq:hemisphere}
 \int_{\sum\sigma_a=0}\!\!
 \Delta_0(\sigma)
 \prod_{a<b}2\sinh\bigl(\pi(\sigma_a-\sigma_b)\bigr)
 \ \operatorname{tr}_\lambda(e^{2\pi\sigma})\,
 \prod_a \Gamma_z(\ii\sigma_a)\,\dd^{k-1}\sigma .
\end{equation}
On the trace-zero hyperplane the Weyl character formula replaces the
hyperbolic product times the character by
\(\det(e^{2\pi q_a\sigma_b})_{a,b}\).

Choose \(\theta\in\R\) with \(|q_a+\theta|<N/4\) for every \(a\),
which is possible exactly when \(q_1-q_k<N/2\). Insert
\(\delta(\sum\sigma_a)\) by Fourier inversion along the line
\(\re\xi=\theta\). The factor \(\exp(2\pi\theta\sum\sigma_a)\)
restricts to one, so the displacement \(\theta\) is auxiliary.
Write \(\xi=\theta+\ii u\) and define
\begin{equation}\label{eq:fbphys}
 F_b(\xi)=\frac1{2\pi}\int_{\R}e^{2\pi(\xi+b)\sigma}
            \Gamma_z(\ii\sigma)\,\dd\sigma,\qquad
 D_{\xi}=(2\pi\ii)^{-1}\partial_{\xi} .
\end{equation}
Dividing \eqref{eq:hemisphere} by \(k!(2\pi)^k\ii^{-\binom k2}\) gives
\begin{equation}\label{eq:physdet}
 \int_{\R}\mathcal H_q(\theta+\ii u)\,\dd u,\qquad
 \mathcal H_q(\xi)=\det\bigl(D_{\xi}^{\,j-1}F_{q_a}(\xi)\bigr)_{a,j=1}^k .
\end{equation}
Indeed the alternant gives \(k!\) equal terms, and each \(D_\xi\)
inserts \(-\ii\sigma\). On the common strip Stirling's formula
makes each one-variable integrand Schwartz, which justifies the
Fourier inversion.

For integral \(b\) the Gamma recurrence gives
\(\prod_j(z_j-D_{\xi})F_b=e^{2\pi\ii \xi} F_b\). In the variable
\(s=\ii\sigma\) it replaces \(\Gamma_z(s)\) by \(\Gamma_z(s+1)\), and
shifting the line back crosses no poles. This equation
continues each row to all \(\xi\), even when the rows have no common
strip. We then study \eqref{eq:physdet} as a period in its own
right. Rowwise continuation alone gives no contour deformation
theorem for \eqref{eq:hemisphere}.

\subsection{An exact decay calculation}
Now specialize to \(z_j=z_*+(j-1)/N\) with \(z_*>0\). Set
\[
 y=e^{2\pi\ii \xi/N}=r e^{2\pi\ii\theta/N},\qquad
 r=e^{-2\pi u/N}.
\]
Gauss's multiplication formula
\(\Gamma_z(s)=(2\pi)^{(N-1)/2}N^{1/2-N(z_*+s)}\Gamma(N(z_*+s))\)
and inverse Mellin transformation of \(\Gamma\), after the change
of variable \(s'=N(z_*+s)\) with \(s=\ii\sigma\), give
\begin{equation}\label{eq:symm}
 F_b(\xi)=\frac{(2\pi)^{(N-1)/2}}{\sqrt N}\,
       e^{2\pi\ii (\xi+b)z_*}\exp(-N\zeta^b y)
\end{equation}
on the convergence strip. The right side supplies the continuation.

Since \(D_{\xi}=N^{-1}y\partial_y\), dividing \(D_{\xi}^j F_b\) by \(F_b\)
gives a polynomial of degree \(j\) in \(\zeta^b y\) with leading
coefficient \((-1)^j\), independent of \(b\). The resulting
determinant is a Vandermonde. If two \(q_a\) coincide modulo \(N\),
the corresponding rows are proportional and \(\mathcal H_q\)
vanishes identically. For distinct residues \(I=\{q_a\bmod N\}\)
we obtain a constant \(c_q\ne0\) with
\[
 \mathcal H_q(\xi)=c_q\,y^\gamma e^{-NyS_I},\qquad
 \gamma=Nkz_*+\binom k2 .
\]
The absolute integral is thus a positive constant times
\[
 \int_0^\infty r^\gamma
 \exp\!\bigl(-Nr\re(e^{2\pi\ii\theta/N}S_I)\bigr)\,\frac{\dd r}{r}.
\]
Since \(\gamma>0\), it converges at zero and diverges at infinity
if the exponential has modulus one. Hence absolute convergence
is equivalent to
\begin{equation}\label{eq:decayphys}
 \re(e^{2\pi\ii\theta/N}S_I)>0 .
\end{equation}
With \(t=-\theta\) the left side is \(h_I(t)\). Thus \(h_I(s)=0<h_I'(s)\)
means that the period changes from growth to decay as \(t\) increases
through \(s\). The \(N\) translates of a nonzero sum enter one unit
apart. Adding one to all \(q_a\) multiplies a \(U(k)\) character by
the determinant. This gives the Pl\"ucker twist on the Grassmannian
and restricts trivially to \(\SU(k)\).

In particular, fix generic \(a\) and take the labels entering at
\(a<s<a+1\). Their heights are positive on \(s<t<s+H\), so the
single line \(t=a+1\) works for every one of them. On \(\Gr(3,5)\)
the label \(013\) has \(S_{013}=e^{\pi\ii/5}(2\cos(\pi/5)-1)\),
giving absolute convergence for \(-3/4<t<7/4\). Its three roots lie
in no open semicircle, so no common displacement makes the original
one-variable integrals in \eqref{eq:fbphys} converge absolutely
on the same line.

\subsection{From labels to projected classes}
Keep \(z_j=z_*+(j-1)/N\) and put \(g_z=(e^{2\pi\ii z_j})_{j=1}^N\).
At an entrance \(s\), expand equivariant classes in the strip
basis \([E_J^s]\) and evaluate their character coefficients at \(g_z\).
This extends the determinant in \eqref{eq:physdet} by linearity.

\begin{lemma}\label{lem:period}
At these parameters the unshifted class \([B_{s,I}]\) gives the
same integrand as \([E_I^s]\). For the normalized generator \(B_O\)
the integrand is multiplied by \((-1)^{\floor{\rho_k(I,s)}}\).
\end{lemma}
\begin{proof}
The entries of \(g_z\) are the \(N\)-th roots of unity multiplied
by \(e^{2\pi\ii z_*}\). Hence
\(\sum_{r\ge0}\mathsf h_r(g_z)x^r=(1-e^{2\pi\ii Nz_*}x^N)^{-1}\).
The Jacobi--Trudi calculation in \eqref{eq:dot} gives the identity
matrix at both \(g_z\) and \(g_z^{-1}\). Right mutation of \(F\)
through a higher bundle \(E_J^s\) subtracts
\(\chi_G(F,E_J^s)^\vee[E_J^s]\) from \([F]\). Evaluated at
\(g_z\), this coefficient is the \(J\)-coordinate of \([F]\),
since duality evaluates the pairing at \(g_z^{-1}\).
Starting with \(E_I^s\), every such correction therefore vanishes.
The shift in \eqref{eq:introgen} gives the sign.
\end{proof}
In particular the line \(t=a+1\) gives absolute convergence for
each generator \(B_O\) of \(\cB_a\).

\section*{Acknowledgments}
The author would like to thank K. Hori for collaboration on related projects.

\subsection*{Use of AI}
Claude and GPT assisted with the initial contour analysis.
GPT-6.3 Astra proposed using the displacement of the Fourier
contour to organize mutations in the derived category and prepared
the mathematical manuscript. The author takes responsibility for
the contents.

\end{document}